\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\SO}{\operatorname{SO}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\PP}{\mathbb P}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\Hg}{\operatorname{Hg}}

\newcommand{\cris}{\mathrm{cris}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Spin}{\operatorname{GSpin}}
\newcommand{\tori}{\mathcal U}

\newcommand{\Balg}{\mathcal B}

\newcommand{\Sp}{\operatorname{sp}}
\title{Lifting cycle classes on powers of K3 surfaces}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Lifting cycle classes on powers of K3 surfaces},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Let a K3 surface over a finite extension of $\mathbb Q_p$, $p\ge5$, have a smooth projective model with a relatively ample line bundle, primitive of degree prime to $p$ on the special fibre. On each power and in each codimension we prove that the rational Hodge conjecture is equivalent to the $p$-adic variational Hodge conjecture for rational special classes generated from the square. Both are equivalent to rational Tate over finitely generated fields of definition in characteristic zero. At neat reduction, including ordinary and supersingular reduction, the comparison treats all special classes. In the totally real case, writing $m$ for the transcendental rank over the Hodge endomorphism field, one lifting problem on the $m$th power suffices for every power. We also treat mixed products. For Zheng's quartic pencil we obtain the variational conjecture on all powers at every smooth prime-field residue modulo $5,7,11,13$ over local fields of degree below $18$, and on mixed products of $1\,485$ explicit surfaces at each of those primes. The full applications to the pencil use Zheng's determinant theorem. The comparison and the applications in smaller degrees are independent of it.
\end{abstract}

\section{Which special classes lift?}\label{intro}

Let $K$ be a finite extension of $\Q_p$ with residue field $k$. Let $\mathcal Y/\mathcal O_K$ be smooth and projective with fibres $Y$ and $Y_0$. For $z$ a codimension-$r$ cycle with rational coefficients on $Y_0$, put
\[
   [z]_K=\mathrm{BO}^{-1}\cl_{\cris}(z)
      \in H^{2r}_{\dR}(Y/K).
\]
Here $\mathrm{BO}$ is the Berthelot--Ogus comparison from de Rham to crystalline cohomology after extension of scalars to $K$. Following Maulik and Poonen \cite[Conjecture 9.2]{mp}, the $p$-adic variational Hodge conjecture asks whether
\begin{equation}\label{eq:vh}
 [z]_K\in\Fil^r
 \quad\Longrightarrow\quad
 [z]_K=\cl_{\dR}(Z)
       \quad\text{for some}\quad Z\in\mathrm{CH}^r(Y)_{\Q}.
\end{equation}
This is a statement about classes. It does not prescribe a deformation of $z$ in a Chow variety. We use rational coefficients on both sides, including when $K$ is a $p$-adic field. We require~\eqref{eq:vh} also after every finite extension of $K$.

Fix a smooth projective K3 surface $\mathcal X/\mathcal O_K$ with a relatively ample line bundle whose special fibre is primitive of degree prime to $p$. Assume $p\ge5$. Write $X$ for the generic fibre and $S$ for the geometric special fibre. In the cohomology of $S^a$ define
\[
       \Balg^r(S^a)
\]
to be the rational span in codimension $r$ of exterior products, with arbitrary permutations of the factors, of classes of cycles on $S$ and $S^2$. Coefficients here are in $\Q$, even in crystalline cohomology. Every cycle involved is defined over some finite residue extension. By \emph{lifting} a special class we mean the conclusion of~\eqref{eq:vh}, allowing a finite extension to define the input. We will check descent to the field where the class is requested.

Choose an embedding $\bar K\hookrightarrow\C$. Use the geometric N\'eron--Severi group and put
\[
 T=\NS(X_{\bar K})^\perp\subset H^2(X(\C),\Q(1)),
 \qquad J=\End_{\Hdg}(T),\qquad m=\dim_J T .
\]
The twist is understood on divisor classes. By Zarhin's theorem \cite{zarhin} the field $J$ is totally real or CM. Call $S$ \emph{neat} if, after a sufficiently divisible extension of the residue field, one eigenvalue from each distinct nontorsion reciprocal pair of linear Frobenius on $H^2(1)$ gives a multiplicatively independent list modulo roots of unity \cite[Definition 5.1]{neat}. Multiplicity is ignored in this definition.

\begin{theorem}\label{th:main}
For each $a,r$, the following are equivalent.
\begin{enumerate}
\item Every class of $\Balg^r(S^a)$ satisfying the filtration condition in~\eqref{eq:vh} lifts.
\item The rational Hodge conjecture holds in codimension $r$ on $X^a$.
\item The rational Tate conjecture holds in codimension $r$ on $X^a$ over finitely generated fields of definition in characteristic zero, including after finite extensions.
\end{enumerate}
If $S$ is neat, part~1 is the unrestricted class version of the $p$-adic variational Hodge conjecture on this power in this codimension. This includes ordinary and supersingular reduction.
\end{theorem}

Tate means surjectivity onto Galois invariants after extending the cycle group to $\Q_\ell$, for every prime $\ell$. The models can be taken over any finitely generated subfield of $\C$ over which the given variety descends. The local field in~\eqref{eq:vh} has no finite generation requirement.

\begin{theorem}\label{th:one}
If $J$ is CM, the three assertions in Theorem~\ref{th:main} hold for all $a,r$. If $J$ is totally real, there is a rational class
\begin{equation}\label{eq:one}
         v\in\Balg^m(S^m), \qquad [v]_K\in\Fil^m ,
\end{equation}
over a finite residue extension, whose liftability is equivalent to the three assertions for all $a,r$ at once. It is alternating in the $m$ transcendental slots. One can take \emph{any} such relative volume whose contraction with itself on $m-1$ slots generates $J$, as described in Section~\ref{sec:one}. Given the field action and one nonzero relative volume, at most $[J:\Q]\le7$ explicit candidates suffice. In particular if $J=\Q$ it suffices to take any nonzero volume. In that case all three assertions hold whenever $\min(r,2a-r)<\dim T$.
\end{theorem}

Thus in the totally real case an algebraic special class in the required filtration is always available. In general we do not know that it lifts. At a nonneat reduction, Theorem~\ref{th:main} does not decide the lifting question for classes outside $\Balg^r$.

\subsection{A pencil and four primes}

Take the following pencil and primes \cite[(1.1)]{zheng}
\begin{equation}\label{eq:pencil}
 X_t\colon -x^4+x^3y+y^3z+z^3w=(27/256)^7t w^4
        \quad\text{in }\PP^3,\qquad
 \mathcal P=\{5,7,11,13\}.
\end{equation}
A good residue at $p$ is an element $b\in\F_p-\{0,1\}$. We say that $t\in\mathcal O_K$ has this residue if $\bar t=b$ in $k$. At such a parameter use the displayed smooth model. Put $h_{11}=2$ and $h_5=h_7=h_{13}=3$.

\begin{theorem}\label{th:pencil}
For every $p\in\mathcal P$ and every $t\in\Q_p$ with good residue, \eqref{eq:vh} holds in all codimensions on all powers of $X_t$. The same holds for $t\in\mathcal O_K$ reducing to a good residue in $\F_p$ if $h_p$ does not divide the absolute ramification index of $K$. In these statements the transcendental rational Hodge structure $T_t$ for any embedding in $\C$ has dimension at least $14$, endomorphism field $\Q$ and Hodge group $\SO(T_t)$. The rational Hodge conjecture holds on all powers, as does rational Tate over finitely generated fields of definition of characteristic zero.

Without any restriction on ramification, at all good residues in $\F_p$ except
\begin{equation}\label{eq:three}
           (p,\bar t)=(5,3),\ (5,4),\ (13,6),
\end{equation}
the same three conclusions about cycles hold. The endomorphism field can now also be CM. At~\eqref{eq:three} the only case left open by the proof is geometric Picard number one with real multiplication of degree seven, with $p\in K^{\times 3}$ and residue degree divisible respectively by $10,6,6$. In particular the ramification index would be divisible by three. Thus the three cycle conclusions hold whenever the residue field is $\F_p$ or $[K:\Q_p]<18$, still requiring $\bar t\in\F_p-\{0,1\}$. If the same complex member admits two such good reductions with distinct pairs $(p,\bar t)$, then $J=\Q$ and the cycle conclusions hold at both, regardless of the local degrees.
\end{theorem}

The ramification condition concerns the field where the lift is first given. Once it holds there is no restriction on extension of the ground field in~\eqref{eq:vh}. For a parameter in a number field one can compare different places by taking the complex embeddings to agree on the field of definition. For $t=-3$ the four residues are $2,4,8,10$. At $5$ and $7$ the Picard test of a1gaoshanlaiyige \cite[Theorem 1]{four} gives geometric Picard number one. The all-powers statement for this example uses a cycle in codimension $21$.

\begin{theorem}\label{th:mixed}
The three conclusions on cycle classes in Theorem~\ref{th:pencil} hold on all mixed products in the following cases. Repetitions are allowed.
\begin{enumerate}
\item At a fixed $p$ take finitely many parameters satisfying the ramification condition of Theorem~\ref{th:pencil}. For distinct parameters in the same residue class assume that whenever their transcendental Hodge structures are isomorphic, they admit a rational Hodge isometry. This hypothesis is automatic for Picard number one, and more generally in odd dimension with equal discriminant square classes.
\item Take rational parameters each having a good residue somewhere in $\mathcal P$. Suppose every pair of distinct parameters has different good residues at some common prime of $\mathcal P$, which may depend on the pair. Then Hodge and Tate hold on every mixed product. Assertion~\eqref{eq:vh} holds at each prime in $\mathcal P$ where the factors used all have good residue.
\item At a fixed $p$ take one parameter per chosen good prime-field residue, each satisfying one of the sufficient local conditions for the cycle conclusions of Theorem~\ref{th:pencil}. The local fields may differ inside $\bar K$. Use their compositum for the mixed product.
\end{enumerate}
In particular, take all $1\,485$ integers in $[1,5005]$ having good residue at every prime of $\mathcal P$. Every mixed product satisfies~\eqref{eq:vh} at all four primes. The size $1\,485$ is optimal for the pairwise separation criterion in part~2. In that part, up to $13$ copies of each distinct parameter all three conclusions are independent of the determinant theorem. For a parameter of geometric Picard number one this allowance increases to $20$.
\end{theorem}

For the last example, one may have $495$ different parameters specializing to the same surface at $5$. A diagonal on the special fibre then gives a correspondence between any two of them. The lifting criterion has to decide whether such correspondences, or tensors made out of many of them, can contribute classes upstairs.

\subsection{The comparison and earlier work}

The divisor case is the $p$-adic Lefschetz theorem of Berthelot and Ogus \cite[Theorem 3.8]{bo}. Emerton \cite[Conjecture 2.2 and Remark 2.3]{emer} asks about specialization of the prescribed cycle and discusses graphs of abelian homomorphisms. Bloch, Esnault and Kerz \cite[Theorem 1.3]{bek} prove an infinitesimal lifting result in rational $K$-theory in a range of characteristics. Antieau, Mathew, Morrow and Nikolaus \cite[Theorem D]{ammn} give the criterion for lifting a rational $K_0$ class to continuous $K$-theory without a small-dimension restriction. See also Costa and Sert\"oz \cite[Section 2]{cs} on the obstruction map and Lyu and Pan \cite[Theorem 1.6]{lyu} on automorphisms. The issue here is the existence of an algebraic class over a field.

For the distinction between rationality over a global de Rham field and membership in a filtration see Ancona and Fr\u a\c til\u a \cite[Question 3.1, Remarks 3.2 and 8.8]{af}. For the need for global coefficients in a crystalline formulation see Howe and Klevdal \cite[Remark 1.1.5]{hk}. Baker \cite[Theorems A(i) and 4.15]{baker} compares the K3 and abelian Berthelot--Ogus maps. His period results in \cite[Theorems 3.10 and 5.2]{baker} use additional abelian hypotheses. The question here was suggested in part by the proposed period theorem in OpenAI's Paper XXIX \cite[Proposition 50.3]{atc}. We use no period transcendence hypothesis.

For quasi-canonical lifts of ordinary K3 surfaces, Yu \cite[Theorem 2.5]{yu} identifies the endomorphism field and Hodge group using a lift of Frobenius. We do not assume such a lift exists. Yang \cite[Lemma 4.9 and Proposition 5.2]{yang} chooses compatible lifts for isocrystal isometries in finite height and relates spin isogenies to K3 isogenies, the latter proposition for $p\ge13$ and degree prime to $p$. Bragg and Yang \cite[Proposition 7.1 and Lemmas 7.3--7.4]{bragg} relate the filtration, spin isogenies and Betti isometries. Their Definition 7.9 and Lemma 7.10 treat perfectly liftable isogenies and composites integral on crystalline cohomology. Here the two lifts in Theorem~\ref{prop:bridge} are prescribed. We treat rational filtered maps, including maps that need not be isometries, by checking all coefficient conjugates of suitable normalizations.

Our principal inputs are the Kuga--Satake comparison of Madapusi Pera \cite{mad}, the CM lifting and square theorems of Ito, Ito and Koshikawa \cite{ito,neat} and the complex Hodge group calculation of Zarhin \cite{zarhin}. On the Hodge side the roles of endomorphisms and relative determinants are classical. See Varesco \cite[Corollary 2.3 and Theorem 2.16]{va} for the CM case and the totally real generators, and Buskin \cite{buskin} for isometries. For the distinct integral question of denominators in contractions see Pineda Montoya and Men{\dj}u\v si\'c \cite[Section 2]{pineda}. Li \cite[Theorem A]{li} gives finite detection on the tenth power for geometric rational Tate over finite fields. The point of Theorems~\ref{th:main} and~\ref{th:one} is to give a rational special-fibre counterpart at a prescribed lift, including when the Picard number jumps.

Zheng proves Hodge and Tate outside a finite exceptional set in each bounded degree and constructs the primitive determinant throughout the smooth pencil \cite[Theorems A and B]{zheng}. His Theorem C treats arbitrary products on a density-one set of rational parameters. More generally, \cite[Corollary 4.6]{zheng} treats all products of complex quartic parameters outside an algebraic exceptional set finite in each bounded degree. This already includes arbitrary collections of transcendental parameters, even with algebraic relations among them. The full applications here use his Theorem B and Corollary 4.7, including the reliance of Theorem B on \cite{dwork}. We use these as external theorems. Our results for the pencil provide explicit local criteria and the variational statement at specified lifts. The four-prime data and Picard test are due to a1gaoshanlaiyige \cite{four,notes}. We check signed Galois actions, independence between residues and the resulting endomorphism fields.

The proof works with a definite real model of the special cohomology. A rational class generated from the square and lying in the filtration is forced into degree zero for a grading in the complexified Lie algebra of a compact group. The endomorphisms of this group can be identified with Hodge endomorphisms via Kuga--Satake varieties. We make the descent of these statements explicit because, for a repeated Frobenius eigenvalue, the special transcendental space need not admit a rational model carrying its full endomorphism algebra.

\section{The algebra of the special square}\label{sec:model}

Take the geometric special fibre $S$. Enlarge its finite field of definition until all divisor classes are defined there, all torsion eigenvalues on $H^2(1)$ are one, and no two distinct eigenvalues become equal on taking a positive power. We may increase the residue degree further without mention. Use linear Frobenius $F$ with the Tate twist, over the enlarged field. Fix $\Omega=\overline{\Q}_p$ containing the local fields under consideration. Compute crystalline cohomology over a finite residue field of definition and extend from the fraction field of its Witt vectors to $\Omega$. This convention commutes with further finite residue extension. In particular no embedding of the completed maximal unramified extension in $\Omega$ is needed. In cohomology with scalars in $\Omega$ let
\[
   P=D_\Omega\oplus W
\]
be the primitive space with the cup form, where $D$ is the rational space of geometric primitive divisor classes and $W$ is the orthogonal complement of all divisors. We leave the polarization, unit and point classes aside for now.

\subsection{Special correspondences}

The following facts fix both the rational structures and the scalar extensions used here. In the supersingular case $W=0$. Otherwise $F$ on $W$ is semisimple, its distinct eigenvalues are the conjugates of an algebraic number $\alpha$ of complex absolute value one, and none is a root of unity. The field $E=\Q(\alpha)$ is CM with involution $\alpha\mapsto\alpha^{-1}$. Write $2s=[E:\Q]$ and let $e$ be the common eigenvalue multiplicity. There is a rational division algebra $B$ of special correspondences, with center $E$, dimension $e^2$ over $E$, and positive involution $*$ given by adjoint, such that
\begin{equation}\label{eq:central}
        B\otimes_\Q\Omega=\End_F(W)
            =\prod_{\sigma:E\hookrightarrow\Omega}\End(W_\sigma).
\end{equation}
Here $W_\sigma$ is the eigenspace for $\sigma(\alpha)$. The form pairs opposite spaces $W_\sigma,W_{\bar\sigma}$ perfectly and vanishes between nonopposite ones.

Indeed use \cite[Theorem 10.1 and Lemma 10.4]{ito} and \cite[Theorem 2.1, Corollary 2.2, Propositions 2.4 and 2.7, Theorem 2.8 and Corollaries 2.9 and 3.6]{neat}. The algebra $B$ is the endomorphism ring of the numerical transcendental motive, acting by crystalline classes. To recall why the realization gives precisely~\eqref{eq:central}, the square theorem away from $p$ gives the rank of the numerical group by semisimplicity and perfect pairing. The characteristic polynomial is the same in crystalline cohomology \cite{km}. In degree four on the square after twist by two, the dimension of the crystalline fixed space is at most the algebraic multiplicity of the eigenvalue one. This multiplicity is the dimension of the fixed space away from $p$ by semisimplicity, hence is the numerical rank. An intersection matrix of cycles of this rank still has the same rank on the crystalline side. It follows that the crystalline classes of those cycles give a basis of the fixed space and that pairing with them detects vanishing. This identifies numerical and crystalline equivalence in codimension two on the square. The semisimple polynomial relation for $F$ away from $p$ is then valid crystallinely as well. The projection to $W$ is algebraic by subtracting from the diagonal the unit and point terms and the divisor projector given by the inverse intersection matrix. Taking its corner proves the assertion. Passing to larger residue fields adds no dimension, by the choice of $F$.

Let $\tori$ be the central torus of norm-one multiplications on $W$, with one independent reciprocal coordinate per pair. It acts trivially on $D$. If $W=0$, omit $B,E$ and take $\tori=1$. In the following, a \emph{rational map on the special side} between $W\oplus A$ and $W\oplus A'$ for rational subspaces of $D$ means an element of
\begin{equation}\label{eq:rational}
                     B\oplus\Hom_\Q(A,A').
\end{equation}
The unitary group of $B$ is taken for $*$, and $B$ acts in~\eqref{eq:central}. In particular~\eqref{eq:rational} becomes the full space of $\tori$-equivariant maps after extending scalars.

\begin{lemma}\label{lem:rational}
In each K\"unneth component, the space $\Balg$ gives a rational form of the $\tori$-invariants. Its complementary pairing is perfect over $\Q$. If $S$ is neat, it contains all rational special cycle classes.
\end{lemma}
\begin{proof}
Work first over $\Omega$. On each pair of slots with entries in $W$, take the pairing tensor and apply elements of $B$ on one side. By~\eqref{eq:central} we get every tensor in $W_\sigma\otimes W_{\bar\sigma}$ for each ordered pair of opposite spaces. A torus-invariant monomial uses the two spaces of each pair equally often. Pair the occurrences and use the preceding generators. Divisor slots are unrestricted. This proves spanning, since special classes on a square are exactly the indicated classes after extension of scalars. The invariant pairing is perfect by the weight decomposition.

Choose a basis and a complementary basis from these rational cycles. Their intersection matrix is rational and invertible. Every rational cycle whose class belongs to this invariant space has rational coordinates by pairing against the second basis. This proves the rational form assertion. Under neatness the powers of $F$ are dense in $\tori$ and remain so after any further extension. Every special cycle is fixed by some power. See also \cite[Proposition 5.3 and Section 5.3]{neat} for neat products and examples.
\end{proof}

The same argument applies to several different reductions provided the chosen eigenvalues are jointly independent modulo torsion, one per \emph{distinct} pair in each row, with no common pairs across rows. Use a separate torus for each row and one diagonal action throughout all the copies of that row. Take products of generators on individual rows. In this situation they exhaust all rational special classes.

\section{Filtrations and the two coefficient fields}\label{sec:fil}

In one row take any finite list $\mathcal X_i$ of polarized lifts of the same polarized $S$, fixing the identifications. Take a common finite extension when making products, and write $T_i$ for the generic transcendental spaces. Put
\begin{equation}\label{eq:spaces}
 D'_i=\Sp\big(\NS(X_{i,\bar K})_{\Q,\mathrm{pr}}\big)\subset D,\qquad
 A_i=D\cap(D'_i)^\perp,\qquad V_i=W\oplus A_{i,\Omega}.
\end{equation}
The generic divisors specialize isometrically. The spaces $V_i$ in~\eqref{eq:spaces} correspond to the generic transcendental complements by Berthelot--Ogus. Use a single embedding $\Omega\hookrightarrow\C$ for the whole list, extending the one chosen for the generic fibres. Combining with de Rham--Betti comparison, always respecting the twists, gives isometries
\begin{equation}\label{eq:comparison}
 c_i:V_i\otimes_\Omega\C\xrightarrow{\ \sim\ } T_i\otimes_\Q\C.
\end{equation}
No rationality of $c_i$ is asserted. The Hodge line gives an isotropic line $L_i\subset V_i$ with
\begin{equation}\label{eq:fil}
 \Fil^1=L_i,\qquad \Fil^0=L_i^\perp,\qquad\Fil^{-1}=V_i.
\end{equation}
The filtered summands here and all projections onto divisor slots come from the Chern class comparison and the inverse divisor intersection matrices.

\begin{lemma}\label{lem:active}
No nonzero rational vector of $A_i$ is orthogonal to $L_i$. If $W\ne0$, then $L_i$ has nonzero projection to the sum of the positive-slope spaces of $W$.
\end{lemma}
\begin{proof}
In the first assertion clear denominators and extend the residue field to define a line bundle. Orthogonality is exactly the condition of the Berthelot--Ogus theorem \cite[Theorem 4.24]{mp}. A power lifts formally and hence algebraically by proper formal existence \cite{formal}. The vector lies in $D'_i$, so is zero.

For the second assertion the negative-slope subisocrystal of twisted cohomology has Newton number $-1$ by \cite[Proposition 2.4]{neat}. If the line had zero projection to the positive slopes, the negative-slope part would be perpendicular to it and contained in $\Fil^0$. Its Hodge number would be nonnegative, contradicting weak admissibility \cite[Theorem 1.1]{cris}, \cite[Proposition 11.5]{ito}, \cite[Proposition 5.4.2]{wa}. Here one uses the full twisted second cohomology over the local field, before extending scalars to $\Omega$.
\end{proof}

\subsection{A compact real form}\label{sec:real}

On $P\otimes_\Omega\C$ we will use a conjugation $\kappa$ for which the form is negative definite on the fixed real space and all rational special maps are real. On $D$ use the given structure and the Hodge index theorem. To construct $\kappa$ on $W$, write
\[
            B\otimes\R=\prod_{\{\sigma,\bar\sigma\}} M_e(\C).
\]
In each factor $*$ is adjoint to a definite Hermitian form by positivity \cite[Corollary 3.6 and Lemma 3.5]{neat}. Rescale it to be positive definite. On the pair $W_\sigma,W_{\bar\sigma}$ choose a unitary basis in the first space and the negative dual basis in the second. Let $\kappa$ exchange these bases antilinearly. In these coordinates the actions of each rational $b\in B$ on the two spaces are conjugate matrices, since the action of $b^*$ on the first is adjoint to that of $b$ on the second for the bilinear pairing. This gives the required real form. It makes every rational cycle in Lemma~\ref{lem:rational} real, since the generators are real. In particular rationality is imposed on the diagrams formed out of the pairings and correspondences. We have not required $W$ to be a rational $B$-module.

For each isotropic line $L=\C l$ define $H(L)$ by eigenvalues $1,-1,0$ on $L,\kappa L,(L+\kappa L)^\perp$. This is a skew operator, since the two lines pair perfectly by definiteness. Its grading splits~\eqref{eq:fil}. The conjugation $\kappa$ reverses this grading. It need not be the Betti conjugation in~\eqref{eq:comparison}.

Write $R_{ij}$ for the rational special maps~\eqref{eq:rational} from $V_i$ to $V_j$ preserving the filtrations, and $R_i=R_{ii}$. Such a map intertwines $H(L_i)$ and $H(L_j)$. Indeed a filtered map has only nonnegative degrees in the Hom space and is real for $\kappa$, hence has only degree zero. The converse is immediate. In particular adjoints take $R_{ij}$ to $R_{ji}$.

\begin{lemma}\label{lem:R}
The algebra $R_i$ is a field. Any nonzero member of $R_{ij}$ is invertible, with inverse in $R_{ji}$.
\end{lemma}
\begin{proof}
There is no proper nonzero self-adjoint idempotent in $R_i$. On $W$ an idempotent is zero or one by the division property. If $W\ne0$, replace it by its complement to make it zero there. Its image is in $A_i$ and it must kill $L_i$ by Lemma~\ref{lem:active}. This contradicts the same lemma by self-adjointness. If $W=0$, replace by the complement if needed to kill $L_i$, with the same conclusion.

For $0\ne f\in R_{ij}$, $f^*f$ is positive semidefinite on the definite real form. Its support projector is a rational polynomial in it by the minimal polynomial and separability. Thus $f$ is injective. Apply the same argument to $f^*$ to get surjectivity. The inverse is filtered and rational, for instance by inverting $f^*f$. Now $R_i$ is a division algebra acting on the one-dimensional space $L_i$. Restriction embeds it into $\C$.
\end{proof}

\section{A common Kuga--Satake comparison}\label{sec:ks}

We now relate the special algebra~\eqref{eq:rational} to Betti maps. The point requiring care is the action on $W$ with its rational algebra $B$. The vector space $W$ itself has only been specified over $\Omega$.

\subsection{Frames for the primitive cohomology}

Use homology $H=H^1{}^\vee$ for the abelian varieties. Use the Clifford sign of the Kuga--Satake construction, reversing the sign of the cup form in this construction as needed. In a single row choose a common level and a common point of the spin cover above $S$ after finite residue extension. At every lift this gives an abelian scheme $\mathcal Y_i$ with the same special abelian variety $Y_0$. Write $Y_i$ for its generic fibre. We use the following choices.
\begin{enumerate}
\item In finite height use exactly the construction of Ito, Ito and Koshikawa \cite[Lemma 2.1, Sections 4--6]{ito}. The primitive space of rank $21$ is enlarged by a fixed perpendicular line $\Lambda$ to a space of rank $22$. The representation is the regular representation of the \emph{full} Clifford algebra of the larger space. The extra vector acts by a quasi-endomorphism, as in \cite[Definition 4.3]{ito}.
\item In the supersingular case use the full Clifford construction on the primitive space itself \cite[Sections 3.4, 3.7 and Theorem 4.17]{mad}. Omit $\Lambda$ in this case.
\end{enumerate}
Here is why the choices can be made simultaneously. The special Chern class has nonzero self-pairing modulo $p$ and so lies outside the isotropic second filtration. The polarized deformation space is smooth of relative dimension $19$ by \cite[Theorem 2.8(3)]{mad}. Primitivity passes to the generic fibre by specialization. Work on an \'etale scheme chart of the ample locus with projective families. Fix the determinant and level data at the special point. In the enlarged construction use the level covers and the finite \'etale spin cover with $\Lambda$-structure in \cite[Propositions 4.6, 5.1 and 5.2, Section 6.2, steps (1)--(5)]{ito}. It is the spin cover over the locus with this structure that we lift along, so we need no \'etaleness of the map forgetting the structure to the enlarged Shimura model. For the unaugmented construction use \cite[Propositions 4.6--4.7]{mad}. The fixed choices lift by henselianity.

The frames include right multiplication, the parity projectors and the primitive inclusion \cite[Sections 2.3 and 4.5--4.7]{ito}. In Betti frames an identification of the extra line extends by Witt's theorem, correcting the determinant by a reflection in the complement if needed. An oriented change of frame lifts rationally by an even product of vectors. In the unaugmented case \cite{mad} uses $H^1$. To dualize a regular frame use the pairing $\tr_{\rm reg}(a^\dagger b)$ with $\dagger$ reversion and regular trace. It is nondegenerate on an orthogonal monomial basis and respects parity. The transpose of left multiplication by a vector is left multiplication by that vector, and the transpose of right multiplication by $b$ is right multiplication by $b^\dagger$. Transposing the vector operators gives the actions on homology of the same special endomorphisms. This convention accounts for the reversal of order under transpose.

Put $H_0=H^1_{\cris}(Y_0)^\vee\otimes\Omega$. The primitive embeddings in Betti and de Rham cohomology for each lift correspond to a single Frobenius-equivariant inclusion
\begin{equation}\label{eq:cliff}
                       P\lhook\joinrel\longrightarrow\End_\Omega(H_0)
\end{equation}
by comparing the two varieties by Berthelot--Ogus. In Clifford frames the vectors act by left multiplication. The comparisons respect the right action, parity, and $\Lambda$ when present. At a lift the image of left multiplication by a generator of $L_i$ is exactly $\Fil^0$ on de Rham homology. Indeed the operator $x$ raises the filtration by one. It has $x^2=0$ and $xy+yx=1$ for multiplication $y$ by a suitably normalized paired vector. Thus its kernel equals its image, of half the dimension, as required. The same proof works in Betti cohomology with the $(1,-1)$ line, and with the conjugate grading for the opposite line.

Here are details on the common inclusion in~\eqref{eq:cliff}. In characteristic zero the polarized horizontal inclusion is the one in \cite[Section 4.5, Proposition 4.6(2)]{mad}, also after enlarging the standard space. In the enlarged case the primitive space is $\Lambda^\perp$ and the regular representation restricts to two copies of the original one by the Clifford decomposition. The comparisons at one unramified lift are \cite[Lemma 4.9]{mad} or \cite[Sections 4.6--4.7, Lemmas 6.2--6.3, Proposition 6.4 and Proposition 11.5]{ito}. In the latter case one uses the diagram of Section 4.6 for the \emph{inclusion} in endomorphisms, then restricts to $\Lambda^\perp$. The comparison with de Rham cohomology is compatible with that diagram by the de Rham compatibility of the characteristic-zero primitive identification \cite[Proposition 4.6(4)]{mad} and the compatibility argument in \cite[Section 11.3, Proposition 11.5]{ito}. Right action and grading are parallel endomorphisms in the construction.

For independence of the lift compare \cite[Theorem 4.15, first assertion, and Theorem 6.23(1)]{baker}. We give the argument for arbitrary ramification. After common finite extension write $k=\F_q$ and fix a uniformizer $\pi$ of $K$. Choose parameters in $W(k)[[t_1,\ldots,t_{19}]]$ at the unramified lift. Pull both families back to the closed polydisc
\[
 \mathfrak D=\operatorname{Spf}\mathcal O_K\langle x_1,\ldots,x_{19}\rangle,
 \qquad t_j\longmapsto\pi x_j .
\]
Every prescribed lift occurs on this disc. The two special families over $\mathbb A^{19}_k$ are constant. We use reduction modulo $\pi$ here, with no constancy assumption modulo $p$. The base is smooth and $x_j\mapsto x_j^q$ fixing $\mathcal O_K$ lifts a power of Frobenius.

By \cite[Section 3, Propositions 3.1 and 3.2 and the intervening base change]{lazda}, de Rham cohomology with its Gauss--Manin connection is the evaluation of the convergent direct image with constant coefficients. By base change that isocrystal comes from the special point. Evaluation at the individual lifts gives the Berthelot--Ogus comparison \cite[Theorems 4.16 and 4.21]{mp}. The horizontal inclusion in these constant frames has entries in $K\langle x_1,\ldots,x_{19}\rangle$ killed by all partial derivatives. The entries are constant by their power series expansions in characteristic zero. At $x=0$ we have the unramified comparison just described. This also works for the parallel right action, grading and extra vector. We use only rational comparison, avoiding the integral issues of \cite[Remarks 6.9--6.10]{ito}.

\subsection{Abelian homomorphisms}

Let $M_0=\End^0(Y_0)$ over the geometric special field and $M_{ij}=\Hom(Y_{i,\bar K},Y_{j,\bar K})\otimes\Q$. Specialization embeds $M_{ij}$ in $M_0$ by rigidity. The realization $M_0\otimes\Omega\to\End_\Omega(H_0)$ is injective. Indeed the trace pairing is rational. For an integral endomorphism $a$, its characteristic polynomial on first cohomology equals $\deg(k-a)$ at every integer $k$ giving an isogeny, by the exterior algebra description and top-degree pullback. The trace is unchanged on homology. The trace radical is an ideal of a semisimple algebra by Poincar\'e reducibility \cite[Chapter I, Proposition 10.1]{milne}. A nonzero ideal would contain a nonzero idempotent, acting up to isogeny as projection onto a positive-dimensional factor and hence of positive trace. Thus the rational trace pairing stays nondegenerate after scalar extension.

\begin{lemma}\label{lem:abelian}
An element of $M_0$ lifts to $M_{ij}$ if and only if on $H_0$ it carries the Hodge filtration for $i$ into that for $j$. For an element of $M_0\otimes\Qb$ the same test characterizes $M_{ij}\otimes\Qb$ if imposed on every coefficient conjugate.
\end{lemma}
\begin{proof}
Compose an integral homomorphism with a polarization of the target lifting to the scheme and take the associated Poincar\'e line bundle on the special product. Its first Chern class has filtration at least one precisely when the homomorphism preserves filtrations, by filtered duality for $H^1$ and the polarization. Indeed the class has only a mixed component by normalization on the axes, and the polarization identifies $\Fil^0$ on homology with $\Fil^1$ on first cohomology. Apply \cite[Example 4.5 and Theorem 4.24]{mp} to the product and algebraize by \cite{formal}. A lifted line bundle gives a homomorphism to the dual of the second abelian variety by restriction to slices followed by subtraction of the zero slice. Undo the polarization and powers by isogenies. Necessity follows by functoriality. For algebraic coefficients extract the rational components by a trace-dual basis in a finite Galois coefficient field. The filtration conditions are linear and hold for every conjugate.
\end{proof}

Coefficient conjugation throughout means acting on the scalar factor of a rational space tensored with $\Qb$. Neither the $p$-adic nor the complex comparison is assumed equivariant for this operation.

\section{The rational spin action}\label{sec:spin}

In the chosen full Clifford frame, the invertible right-linear, grading-preserving operators that normalize the vector space by conjugation and fix $\Lambda$ pointwise form $\Spin(P)$. Right linearity gives left multiplication, parity gives the even part, and normalization is the Clifford group condition. The kernel on vectors consists of scalars. Over an algebraic closure a product of an even number of reflections lifts by Clifford multiplication. In the enlarged frame, fixing the extra vector restricts the image to $\SO(P)$, and the same lifts using only $P$ already suffice. These descriptions hold also for maps between two Betti frames, using their orientations and their identifications with the reference model.

Write $U(B,*)$ for the rational group of $b\in B^\times$ with $bb^*=1$, omitting it when $W=0$. The essential rationality statement is the following.

\begin{proposition}\label{lem:spin}
The inverse image in $\Spin(P)$ of
\begin{equation}\label{eq:inverse}
       \SO(D)_\Omega\times U(B,*)_\Omega
\end{equation}
is the extension of a rational group inside $M_0^\times$. Its projection to $\SO(D)\times U(B,*)$ is a surjection defined over $\Q$, using precisely the special correspondence action~\eqref{eq:central}.
\end{proposition}

\begin{proof}
In the supersingular case we need the direction from primitive divisors to special endomorphisms in \cite[Theorem 4.17(4)]{mad}. Here is a direct rational verification. Write $h$ for the polarization. The rank-$22$ divisor lattice has discriminant of valuation at most $20$ by \cite[Chapter 17, Proposition 2.19]{huy}. Its pairing modulo $p$ has rank at least two by elementary divisors. Split off $h$ over $\Z_p$. Since $p$ is odd, the integral orthogonal lattice contains a vector $v$ of unit square at $p$. Indeed the local orthogonal lattice is the completion of the integral one, and its reduction contains such a vector by polarization.

For any integral $w$ in that lattice, take $a=v$ or $v+pw$. In either case the intersection matrix of $h,a$ is invertible modulo $p$. Their first Chern classes in $H^1(S,\Omega^1_S)$ are independent, by cup product. On the formally smooth K3 deformation space each line bundle imposes one equation \cite[Theorem 2.8(1)--(2)]{mad}. Their tangent functionals are independent by the Atiyah class calculation in the proof of \cite[Lemma 4.3]{lm}. We use only that calculation here. The two equations thus cut out a formally smooth locus over the Witt ring. After finite residue extension lift both bundles and algebraize using $h$ \cite[Tags 089A and 0CTK]{formal}. Lift the fixed spin point as in Section~\ref{sec:ks}.

On this auxiliary lift the image of $a$ in the Betti endomorphism space is a Hodge endomorphism of abelian homology, hence a quasi-endomorphism by \cite[Chapter I, Theorems 1.1 and 2.9]{milne} and rigidity. Specializing and using~\eqref{eq:cliff} gives the action of $a$ in $M_0$. Subtract the two actions and divide by $p$ to obtain the action of $w$. The lifts may differ. Now the Clifford relations hold in $M_0$ by faithfulness. Even products of vectors give the desired spin group over $\Q$ with its rational action on $D$.

In finite height use the rational group $I$ of \cite[Definition 8.1]{ito}. By \cite[Lemma 3.1, the definition before (3.3) and Theorem 3.4(2)]{neat} it is a subgroup of $M_0^\times$ with a rational surjection
\[
                 \tau:I\longrightarrow\SO(D)\times U(B,*)
\]
of kernel the scalar group, after the finite residue extension already allowed. This assertion in \cite{neat} identifies the action away from $p$. We explain why it gives the stated crystalline action. This matters because knowing only the abstract isomorphism type of the group would not suffice.

By \cite[Sections 2.3, 4.7 and 8.1]{ito}, the crystalline action preserves the defining tensors and so belongs to the spin group fixing the extra vector. Every $u\in I(\Q)$ belongs to a maximal rational torus of $I$, by the compactness modulo scalars used in the proof of \cite[Theorem 3.4(2)]{neat}. Apply \cite[Theorem 9.7 and its proof]{ito} to this torus. It gives a CM lift with the chosen special spin point. In that proof (pp.\ 54--55), the torus acts through quasi-endomorphisms of the lifted abelian scheme with the chosen $\Lambda$-structure. This auxiliary lift can depend on $u$, since only its special spin point and inclusion~\eqref{eq:cliff} must stay fixed. On the primitive cohomology its action is conjugation via the primitive embedding, and the action on the special $\ell$-adic space is that of $\tau(u)$ for $\ell\ne p$. The polarization remains ample since it is ample on the closed fibre. Thus these lifts have projective scheme models.

The primitive Hodge isometry so obtained, extended by the identity on the polarization, is algebraic by Buskin \cite[Theorem 1.1]{buskin}. One can take the correspondence over an algebraic closure of the local lift field. Indeed spread it over a smooth connected base there and take a closed point, since the cohomology of the constant ambient variety is constant. Its specialization acts on the primitive motive by $\tau(u)$, by the comparison away from $p$ and faithfulness on the numerical square. In crystalline cohomology the same specialization acts by conjugation by $u$ by~\eqref{eq:cliff} and comparison for cycles. By the numerical and crystalline identification in Section~\ref{sec:model} this is the required action of $\tau(u)$. These equalities hold on a dense set, since $I(\Q)$ is Zariski dense as used in \cite[Theorem 3.4]{neat}. They therefore hold over $\Omega$. The full inverse image is obtained because the projection is onto and the scalar kernel is included.
\end{proof}

Here and below the cycle-class comparison used for specialization is that of \cite[Section 9.2]{mp}, see also \cite[Section 7, condition (SP$_{\rm cl}$)]{baker}. In the projective case it follows by resolving the structure sheaf of the flat closure of an integral cycle by a finite complex of vector bundles on the regular model. The restriction is a resolution on both fibres by flatness. The Chern character in the codimension of the cycle represents its fundamental class on each fibre with the scheme multiplicities \cite[Chapter 18]{fulton}. The splitting principle reduces compatibility to first Chern classes and products, as in \cite[Corollaries 11.3 and 11.6]{ito}. We use the corresponding smooth proper base change compatibility away from $p$.

\paragraph{Simple spectrum.}
There is a shorter verification for the application to the pencil. If $e=1$ and $S$ is neat, $B=E$ and $U(B,*)=\tori$. The inverse image of $\tori$ acting trivially on $D$ is a torus of dimension $s+1$. Use the inverse dual of linear Frobenius on $H^1$ for the Frobenius on $H_0$. A sufficiently divisible power $\Phi$ is induced by the corresponding power of the inverse Frobenius quasi-isogeny and belongs to this group by the Clifford description. Its conjugation on $W$ generates a dense subgroup of $\tori$. Its determinant on $H_0$ is a nonzero power of the residue cardinality up to sign, multiplicatively independent of the weight-zero eigenvalues by absolute values. Thus its powers are dense in the inverse image. In $M_0^\times\times\tori$ take the Zariski closure over $\Q$ of the pairs $(\Phi^j,F^j)$, taking matching Frobenius powers on the two sides. Formation of this closure commutes with scalar extension, by separating coefficients in any polynomial relation in a rational basis of their span. It therefore becomes the graph of the projection on this inverse image. Its first projection is a closed immersion by descent. The lifted rotations on $D$ commute with this inverse image in the Clifford group, and the two groups together give the full inverse image of~\eqref{eq:inverse}, since they contain the scalar kernel and project onto both factors. Here rotations on $D$ lift by even products as above. In the unaugmented frame the needed action of divisors follows from \cite[Theorem 4.17(4)]{mad}, or by taking a Picard-preserving lift \cite[Corollary 4.2]{lm} and specializing Hodge endomorphisms via~\eqref{eq:cliff}. In this verification one may use the unaugmented frame throughout.

\section{Filtered maps between two lifts}\label{sec:bridge}

\begin{theorem}\label{prop:bridge}
For lifts of a common polarized special surface the comparisons~\eqref{eq:comparison} induce a rational isomorphism
\begin{equation}\label{eq:hom}
       R_{ij}\ \xrightarrow{\ \sim\ }\ \Hom_{\Hdg}(T_i,T_j),
          \qquad f\longmapsto c_j f c_i^{-1}.
\end{equation}
It respects adjoints and composition.
\end{theorem}

\begin{proof}
We give both directions. They concern rational spaces, even though the normalizations in the proof use algebraic coefficients.

\paragraph{An isometry over algebraic coefficients.}
Take $0\ne f\in R_{ij}$. In the field $R_i$ let $a=f^*f$. It is invertible and diagonalizable. In $R_i\otimes\Qb$ take $b$ with $b^2=a^{-1}$ fixed by the scalar-linear adjoint. For example interpolate inverse square roots on the distinct eigenvalues of $a$. Then $f b$ is an isometry. Every coefficient conjugate is an isometry preserving the filtration, since its two factors lie in the corresponding scalar extensions of filtered maps. Extend to the whole primitive space by an isometry $D'_i\to D'_j$ over $\Qb$. The action on $W$ belongs to $U(B,*)$ and thus has determinant one there by the opposite pairs in~\eqref{eq:central}. Choose the extension on $D'_i$ to obtain determinant one on $D$. If $D'_i=0$, the full dimension is odd, so choose the sign of $b$ instead.

Proposition~\ref{lem:spin} gives a spin lift $u\in(M_0\otimes\Qb)^\times$. For \emph{every} coefficient conjugate, conjugation on the primitive space is the corresponding conjugate of our extended isometry. This follows from rationality of the projection, with the convention~\eqref{eq:rational}. Each sends $L_i$ to $L_j$. By the image description of the filtration in Section~\ref{sec:ks}, it carries the filtration on $H_0$ for $i$ to that for $j$. Lemma~\ref{lem:abelian} therefore lifts $u$ to $M_{ij}\otimes\Qb$. The inverse lifts too and the lifts are inverse by specialization.

On Betti homology these lifts are Hodge maps with algebraic coefficients. Conjugation on endomorphisms carries the primitive subspace for $i$ onto that for $j$, and $T_i$ onto $T_j$, after scalar extension. These assertions can be checked first over $\C$ by the comparison~\eqref{eq:cliff}, then over $\Qb$ since the Betti embeddings are rational. Consequently $c_j f b c_i^{-1}$ has algebraic coefficients in the Betti Hom space and belongs to $\Hom_{\Hdg}(T_i,T_j)\otimes\Qb$. For the latter assertion one uses the conjugation tensor of abelian Hodge maps and the rational Hodge embeddings and projections of the primitive subspaces. Moreover the same procedure for each coefficient conjugate of $u$ gives the corresponding coefficient conjugate of this Betti map. Explicitly, for $h=fb$ and a coefficient automorphism $\gamma$,
\begin{equation}\label{eq:coeff}
  {}^\gamma(c_j h c_i^{-1})=c_j\,{}^\gamma h\,c_i^{-1}.
\end{equation}
This follows because specialization and its inverse on the image are rational linear maps on abelian homomorphisms. On the left $\gamma$ acts on the resulting algebraic Betti matrix. No action on the comparison matrices is used.

\paragraph{Removing the normalization.}
Write $b^{-1}$ as a linear combination over $\Qb$ of its spectral idempotents. Those idempotents are linear combinations of sign operators with square one in $\Qb[a]$, for instance $d=(1-(1-2d))/2$ for an idempotent $d$. Hence $f$ is a linear combination of isometries $fb\varepsilon$, with $\varepsilon$ self-adjoint of square one, all of whose coefficient conjugates preserve the filtered lines. If an overall minus sign is needed for orientation, absorb it in the linear combination. Identity~\eqref{eq:coeff} applies to each term. Thus the Betti map with algebraic coefficients obtained by this linear combination has every coefficient conjugate equal in the fixed comparison to $c_j f c_i^{-1}$, since $f$ itself is rational. It is rational.

\paragraph{The reverse inclusion.}
A nonzero Hodge map $g:T_i\to T_j$ is invertible by simplicity. Repeat the normalization with $g^*g$, which lies in the field $\End_{\Hdg}(T_i)$ and is self-adjoint. As above express $g$ as a linear combination of isometries with algebraic coefficients, all coefficient conjugates of which are Hodge maps with algebraic coefficients. Extend them over the primitive generic divisor spaces to oriented isometries of the primitive Betti spaces, adjusting a sign as before.

For each such isometry lift it in Betti Clifford frames to an even right-linear operator $u_B$ over $\Qb$ fixing the extra line pointwise if present. Every coefficient conjugate sends both extremal lines to their counterparts. The image description in Section~\ref{sec:ks} shows that these operators are Hodge maps on homology over $\C$. Extract their rational components by the trace argument of Lemma~\ref{lem:abelian}. A rational Hodge map on abelian homology gives a complex-linear map carrying one lattice into the other after clearing denominators. Thus it is induced by a homomorphism up to isogeny \cite[Chapter I, Theorem 2.9]{milne}. Such homomorphisms descend from $\C$ to $\bar K$ by spreading and rigidity \cite[Chapter I, Theorem 1.1]{milne}. Specialize these operators and their inverses to obtain $u_0\in(M_0\otimes\Qb)^\times$.

By~\eqref{eq:cliff} this operator is even, right-linear, fixes the extra vector and normalizes the primitive space. Its components are defined over a common finite residue extension, so its action commutes with a sufficiently divisible power of linear Frobenius. Conjugation on $P$ therefore preserves $D_\Omega$ and $W$, acting on $W$ through $U(B,*)_\Omega$ by~\eqref{eq:central}. As the total determinant is one and that on $W$ is one, it acts on $D$ with determinant one. Thus $u_0$ belongs to the inverse image of Proposition~\ref{lem:spin}. Since that group is defined over $\Q$ inside $M_0^\times$, the membership and the projection are over $\Qb$. Comparison identifies $D'_i$ with $D'_j$ under this map. Restrict to their complements. We have obtained special maps with algebraic coefficients compatible with coefficient conjugation, this time starting on the Betti side.

Combining the isometries gives a rational special map, since all coefficient conjugates compare with the same $g$. Its filtration compatibility follows from that of $g$ under de Rham comparison. It is in $R_{ij}$. The assertions on composition and adjoints are immediate from~\eqref{eq:comparison}.
\end{proof}

Taking $j=i$ in~\eqref{eq:hom} gives $R_i=J_i$ under comparison. This is a statement about endomorphisms of cohomology. No algebraicity of the Kuga--Satake correspondence on the product with the K3 surface has been assumed.

\section{The stabilizer of the filtered tensors}\label{sec:compact}

Take one or more lifts in a row. We may also take several rows, always using a separate torus $\tori_b$ for each and its diagonal action on the lifts in that row. Use the rational tensor spaces of Lemma~\ref{lem:rational}, with products between rows. We project away the generic algebraic slots using the rational projectors of Section~\ref{sec:fil}. The projections preserve the filtrations. Expanding a divisor slot in a basis using its inverse intersection matrix, we need only tensors
\begin{equation}\label{eq:tensors}
                 v\in\bigotimes_i V_i^{\otimes a_i}
\end{equation}
in the rational form of the torus invariants. Let $\mathfrak g$ be the complex Lie algebra of their pointwise stabilizer in $\prod_i\SO(V_{i,\C})$, using just the rational tensors belonging to $\Fil^0$ and taking all tuples of exponents. We have written $V_{i,\C}=V_i\otimes_\Omega\C$.

\begin{lemma}\label{lem:compact}
The Lie algebra $\mathfrak g$ is reductive and acts completely reducibly. It contains the Lie algebra of $\prod_b \tori_b$ and the tuple $(H(L_i))_i$. Moreover
\[
 \Hom_{\mathfrak g}(V_{i,\C},V_{j,\C})
     = R_{ij}\otimes\C
\]
in a common row. For different rows with $W\ne0$ on both sides this Hom space is zero. In every tensor space~\eqref{eq:tensors}, the rational tensors in $\Fil^0$ give a rational form of the $\mathfrak g$-invariants.
\end{lemma}

\begin{proof}
Every defining tensor is real for $\kappa$. Hence $\mathfrak g$ is the complexification of a compact Lie algebra in the definite orthogonal groups. Its representation is completely reducible. The torus assertion is immediate. The tuple of the $H(L_i)$ splits the tensor filtration by total eigenvalue. Each defining tensor has only nonnegative degrees and $\kappa$ exchanges opposite degrees. Only degree zero remains, proving the second inclusion.

We explain descent. For every $\gamma\in\Aut(\C/\Q)$ there is a $\gamma$-semilinear isometry on the special spaces preserving the rational diagrams. On $D$ act on coordinates in a rational basis. On $W$ require that the semilinear map commute with each rational element of $B$. To construct it, carry the $\sigma$-space to the $\gamma\sigma$-space by an intertwiner. After twisting by $\gamma$ these are simple modules for the same full matrix algebra in~\eqref{eq:central}. Choose this map on one side of each pair and use the inverse dual for the other. The identity for the adjoint involution makes the latter an intertwiner too. Make one choice for every row. The ambiguity is precisely a scalar on one side of each pair and the reciprocal scalar on the other. These choices therefore act unambiguously on torus invariants. Since they fix all the rational generators of Lemma~\ref{lem:rational}, they are ordinary coefficient conjugation there.

The semilinear maps need not preserve $L_i$. They nevertheless preserve $\mathfrak g$, since they fix \emph{each} defining rational tensor. Thus the $\mathfrak g$-invariants, already torus invariant, descend to a rational subspace. For example take a reduced row echelon basis in rational diagram coordinates. Its entries are fixed by every $\gamma$ and so are rational. A rational vector in this subspace belongs to $\Fil^0$ by the tuple of grading operators. The converse holds by definition. Applying this to two slots and using the pairing identifies the commutant in a common row with the stated filtered maps. Between different rows the torus only permits maps between the $A$-parts when both $W$'s are nonzero. A rational such map preserving the filtrations must kill $L_i$ by Lemma~\ref{lem:active}. Its rational coordinate functionals on $A_i$ therefore vanish by the same lemma.
\end{proof}

\subsection{A rank-two grading}

\begin{proposition}\label{prop:zar}
The projection of $\mathfrak g$ on $V_{i,\C}$ is the full centralizer of $R_i$ in $\mathfrak{so}(V_{i,\C})$.
\end{proposition}
\begin{proof}
We give the Lie algebra argument since the real form used for Lemma~\ref{lem:compact} is definite and the grading there has no polarization of K3 type. Suppress $i$, set $R=R_i$ and write $\mathfrak a$ for the projection. By Lemmas~\ref{lem:R} and~\ref{lem:compact}, the commutant is the product of copies of $\C$ indexed by embeddings of $R$. The simultaneous eigenspaces $V_\sigma$ for $R$ are absolutely irreducible and pairwise inequivalent as $\mathfrak a$-modules by complete reducibility. Here the subscript denotes an embedding of $R$, not of the field $E$ of Section~\ref{sec:model}. Adjunction on $R$ is complex conjugation by Theorem~\ref{prop:bridge} and Zarhin. The line $L$ is in one block, and $\kappa L$ in the conjugate block.

If $R$ is totally real, let $U$ be the block containing both lines. Write $U=L\oplus N\oplus\kappa L$ with $N=(L+\kappa L)^\perp$ in $U$. Here $\dim U=m\ge3$ by Zarhin. The grading element $H=H(L)$ is supported on $U$. Its adjoint grading on $\mathfrak a$ has only degrees $1,0,-1$. In $\mathfrak{so}(U)=\bigwedge^2 U$ the two nonzero degrees of $\mathfrak a$ are
\[
                 L\wedge N_+,\qquad (\kappa L)\wedge N_-
                    \quad (N_\pm\subseteq N).
\]
They are supported solely on this block. The degree-zero part preserves $N_+,N_-$ and $\kappa$ exchanges them. The sum $L+\kappa L+N_++N_-$ is stable, hence $N_++N_-=N$ by irreducibility.

Brackets show that $u\wedge v$ belongs to the degree-zero part for $u\in N_+$, $v\in N_-$, after subtracting a multiple of $H$. If $N_+$ is not totally isotropic, apply $u\wedge v$ to $u'\in N_+$ with $(u,u')\ne0$. This gives $v\in N_+$, hence $N_+=N_-=N$. Otherwise both spaces are totally isotropic. Then $L\oplus N_-$ is stable under the three degrees, contradicting irreducibility. Thus in the real case the entire $\mathfrak{so}(U)$ occurs separately.

If $R$ is CM, the block $U$ containing $L$ is paired with its opposite. On $U$ the grading is a rank-one projector onto $L$ along a complement $N$, and on the opposite block it is the negative dual. Other blocks see zero. The nonzero degrees are supported on this single pair. They project on $U$ to subspaces of $\Hom(L,N)$ and $\Hom(N,L)$. The first is all of $\Hom(L,N)$ since its image together with $L$ is stable. Applying the same argument to the dual, with the grading negated, gives the second. Brackets and the grading element supply all of $\mathfrak{gl}(U)$ acting with the negative dual on its partner, also when $\dim U=1$.

Finally, the semilinear maps of Lemma~\ref{lem:compact} permute the embeddings of $R$ transitively while preserving $\mathfrak a$. Thus the full independent blocks just obtained occur at every embedding or conjugate pair. They give exactly the asserted centralizer.
\end{proof}

\section{Comparison in each codimension}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use a single index in Section~\ref{sec:compact}, allowing every number of slots. Proposition~\ref{prop:zar}, Theorem~\ref{prop:bridge} and Zarhin's theorem \cite[Theorems 2.2.1 and 2.3.1]{zarhin} (see also \cite[Theorem 13]{charles} at the Lie algebra level) identify the Lie algebras
\begin{equation}\label{eq:compare}
           c\,\mathfrak g\, c^{-1}
          =\mathfrak{so}(T_\C)^J
          =\Lie\Hg(T)_\C.
\end{equation}
The superscript denotes the centralizer. Since the Hodge group is connected, Lemma~\ref{lem:compact} gives the following equality of \emph{complex spans} for every tensor power. On the special side take the rational tensors generated from the square that lie in the required filtration. On the generic side take the rational Hodge tensors. Under~\eqref{eq:comparison} their complex spans coincide. Because the divisor and degree-zero and top classes compare, the same holds on $H^{2r}(X^a)(r)$ with the corresponding rational spaces.

We spell out the consequence for cycles. The specialization of a rational generic class of a cycle belongs to the complex span on the left. It has rational intersection numbers with every member of the complementary space of Lemma~\ref{lem:rational}. Hence it lies in the rational form given by that lemma. Indeed it suffices to use the invertible pairing on the full space generated from the square, before imposing the filtration. The class automatically satisfies the filtration condition. A Betti cycle can be taken over $\bar K$ by spreading as in Section~\ref{sec:spin}. Thus if Hodge holds, the specializations of a rational cycle basis of the Hodge space form a rational basis of the special filtered space, since the dimensions and independence agree after scalar extension. This gives all the required lifts. Conversely if every rational filtered class in this space lifts, the classes of the generic cycles span the Hodge space by the same dimension argument. This implies rational Hodge.

A cycle constructed over $\bar K$ is defined over a finite extension. When the desired de Rham class is defined over the original local field, the normalized pushforward represents it over that field. This follows either by the trace in de Rham cohomology or by summing the conjugates after passage to a Galois extension. This also deals with every further finite base change in~\eqref{eq:vh}.

For K3 surfaces and their products the Mumford--Tate conjecture holds \cite[Remark 4.10(2), Theorem 10.3 and Remark 10.4(iii)]{commelin}. In particular it applies over any common finitely generated field of definition of the factors. The Hodge classes after scalar extension correspond to the invariants of the connected algebraic monodromy group. If Hodge holds, write a Galois-invariant class as a $\Q_\ell$-linear combination of geometric cycle classes. Their representatives can be spread to the algebraic closure of the field of definition and taken over one finite Galois extension. Apply normalized pushforward to the combination. Restriction returns the original class by invariance of the combination, even if its individual terms move. Conversely pass to a finite extension giving connected monodromy. Under Tate surjectivity the rational span of classes of cycles in Betti cohomology has the dimension of the rational Hodge space by comparison. This proves the equivalence with Tate. These arguments also apply to a form of the product after adjoining a field of definition of the isomorphism and using invariance of connected monodromy under finitely generated field extension. The last assertion follows from Lemma~\ref{lem:rational} and the ordinary and supersingular cases of \cite[Section 5]{neat}.
\end{proof}

\section{One lifting problem}\label{sec:one}

\begin{proof}[Proof of Theorem~\ref{th:one}]
For the CM case use the known Hodge theorem for powers \cite[Theorem 3.3]{ram}, \cite[Corollary 2.3]{va}, with the isometry input now given by Buskin. In brief, the norm-one elements span a CM field over $\Q$ by density of the Cayley parametrization of the unitary torus. In split coordinates the torus characters of multiplication on the field are distinct and linearly independent as functions. These elements are Hodge isometries, algebraic by extension over the divisor part and Buskin's theorem \cite{buskin}. The unitary invariants are generated by the resulting pairings, since over $\C$ each conjugate pair of blocks has a general linear group acting on the standard module and its dual. Apply Theorem~\ref{th:main}.

Suppose $J$ totally real. Identify $J=R$ by Theorem~\ref{prop:bridge}. The definite special model has a distinguished subspace in the $m$th tensor power,
\begin{equation}\label{eq:volume}
       \mathcal D_\C
         =\bigoplus_{\sigma:J\hookrightarrow\C}
                      \bigwedge^m V_\sigma
            \ \subset\ \bigwedge^m V_\C .
\end{equation}
The space~\eqref{eq:volume} is fixed pointwise by $\mathfrak g$ by Proposition~\ref{prop:zar}. The semilinear maps in Lemma~\ref{lem:compact} permute the lines, so it descends to a rational subspace $\mathcal D$ of $\Balg^m(S^m)$. Every vector there has filtration at least zero after twisting. Acting by $J$ in one slot makes $\mathcal D$ a line over $J$. In particular every nonzero rational element projects nontrivially to every embedding line, since it generates this module. Its comparison is the direct sum of the generic relative volume lines over $\C$.

Contract two copies of $v\in\mathcal D$ using the form on $m-1$ corresponding slots, leaving two slots and identifying the result with an endomorphism $a(v)$ by the form. This is a rational special correspondence. Mixed terms for unequal embeddings vanish by orthogonality. On each block we obtain a scalar, nonzero if the component of $v$ is nonzero. Indeed, in an orthonormal basis the contraction of an unnormalized alternating tensor with itself is $(m-1)!$ times the identity. Thus $a(v)\in J$, by descent or by~\eqref{eq:compare} and Lemma~\ref{lem:compact}.
Here is a finite choice rule. Given the $J$-action and any $0\ne v_0\in\mathcal D$, let $\theta$ be a totally positive primitive element of $J$, obtained by adding a large integer to a primitive element. Write $d=[J:\Q]$. Use the candidates
\begin{equation}\label{eq:finite}
       v_n=\theta^n v_0,\qquad
       a(v_n)=\theta^{2n}a(v_0),\qquad 0\le n<d .
\end{equation}
The middle equality holds on each embedding line by contraction. Fix one embedding $\sigma$. If $a(v_n)$ generates a proper subfield, some $\tau\ne\sigma$ agrees with $\sigma$ on it. For a fixed $\tau$ this equality occurs at most once, since $a(v_0)$ is nonzero and $\sigma(\theta)/\tau(\theta)$ is positive and different from one. Thus at least one of the $d$ candidates works. There are at most seven since $3d\le md\le21$. This selects a volume once the field action is known.

If such a $v$ lifts, its self-contraction gives an algebraic generator of the Hodge endomorphism field, since~\eqref{eq:comparison} preserves the forms. The lifted cycle and this field acting on one leg then generate all the relative volume lines after scalar extension. Invariant theory for the independent special orthogonal groups gives all Hodge tensors from those volumes and the block pairings \cite[Theorem 2.16]{va}, \cite[Theorems 2.1 and 3.1, Example 4.1]{weyl}. The latter use just the endomorphisms and the inverse form. Algebraic correspondences implement contractions, projectors and permutations. This proves Hodge over $\Q$ by extension of scalars and hence all three assertions. The converse is part~1 of Theorem~\ref{th:main}.

If $J=\Q$, pairings alone suffice in any summand with fewer than $\dim T$ transcendental slots. The pairing lifts by subtracting the divisor and degree-zero and top projectors from the diagonal. In codimension $r$ on $X^a$ there are at most $\min(r,2a-r)$ such slots, by the degree and complementary degree. This proves the bound.
\end{proof}

\section{Tests over prime fields}\label{sec:global}

The global question about powers can be tested at ordinary primes with small Picard jump. In this section $F$ denotes normalized Frobenius over the prime field on $H^2(1)$. Write $[F^j]$ for the corresponding two-slot tensor via the cup form. It is the middle K\"unneth component of a normalized Frobenius correspondence, with the transpose used for negative $j$. For convenience put
\[
         \beta_j=[F^j]-[F^{-j}].
\]
We can use the polarization squared divided by its degree for the point projector. All antisymmetrizations below are over $\Q$.

\begin{theorem}\label{cor:global}
Let $X_\C$ be any complex projective K3 surface with totally real $J$ and fix a primitive polarization. Put $d=[J:\Q]$, $\rho=22-md$ and $k=\lfloor m/2\rfloor$. For infinitely many primes $p$ there is a model over $\Z_p$ with a complex realization equal to the given polarized surface and ordinary special fibre $S$ of geometric Picard number
\[
                  \rho+(m-2k)d .
\]
Every geometric divisor class of $S$ is defined over $\F_p$. At any of these models one can choose the single test~\eqref{eq:one} over $\F_p$ in the rational span of
\begin{equation}\label{eq:test}
 \begin{cases}
 \operatorname{Alt}(\beta_{j_1}\otimes\cdots\otimes\beta_{j_k}) & m=2k,\\
 \operatorname{Alt}(u\otimes\beta_{j_1}\otimes\cdots\otimes\beta_{j_k}) & m=2k+1,
 \end{cases}
\end{equation}
where in odd rank $u$ ranges over a rational basis of the space $A$ of special divisor classes perpendicular to all specialized generic divisors. One may use $1\le j_i\le kd$. At such a place lifting that test to $\Q_p$ is equivalent to rational Hodge and Tate on all powers and to~\eqref{eq:vh} for all powers after all finite extensions.
\end{theorem}

\begin{proof}
We first explain the choice of reduction, including for surfaces transcendental over $\Q$. Spread out the polarized surface over a smooth integral variety over a number field, with a relatively ample polarization. After a generically finite base change and shrinking, assume connected algebraic monodromy on $H^2_{\et}(1)$ at the coefficient prime $3$, and trivial action modulo $3$. Choose a closed point with the full $3$-adic image, using the Hilbert irreducibility method of Terasoma \cite{ter} as in \cite[Section 8]{mp}.

For completeness let $G$ be the compact image, $G_j=G\cap(1+3^jM_{22}(\Z_3))$. For $j\ge1$ the groups $G_j/G_{j+1}$ are subspaces of $M_{22}(\F_3)$ via $(g-1)/3^j$ modulo $3$, and cubing gives inclusions of successive subspaces. They stabilize at some $N$. A closed subgroup surjecting modulo $G_{N+1}$ surjects on all successive quotients by cubing and hence is $G$ by successive approximation. The finite connected cover for $G/G_{N+1}$ has connected fibre at some closed point by Hilbert irreducibility \cite[Proposition 8.5(e)]{mp}. This gives the asserted point. In dimension zero one simply uses the given number-field model after extension.

At this specialization the Picard number, $d$, the totally real type and $m$ are unchanged. Indeed the common connected monodromy group determines the divisor invariants, the commutant on their orthogonal complement and its adjoint involution by Mumford--Tate. In the real case the involution is the identity, whereas it is nontrivial in the CM case. Apply Bogomolov and Zarhin \cite[Theorem 0.1]{bz} and Charles \cite[Theorem 1]{charles} to this number-field specialization. After finite extension the ordinary primes and those of the indicated Picard number each have density one. These density-one assertions persist on further finite extension, since norms can only increase and the number of places above a place is bounded. Take degree-one primes outside the finite set of ramification, bad models and primes dividing six times the polarization degree. Indeed places of residue degree greater than one have convergent sum of inverse norms and so density zero. The completions at the remaining degree-one places are $\Q_p$.

At each such place the special Frobenius fixes all divisor classes. Indeed its action on the saturated lattice cut out by the rational $3$-adic divisor subspace is of finite order and is identity modulo $3$ by smooth proper base change. The congruence kernel at $3$ has no torsion, as also follows from the preceding cubing calculation. Divisor classes over the algebraic closure descend to $\F_p$ by vanishing of its Brauer group.

Use a smooth integral model of our parameter variety near the reduction of the chosen closed point, omitting finitely many more primes. Take \'etale coordinates there and choose lifts of the residue coordinates to $\Z_p$ algebraically independent over $\Q$. Hensel's lemma gives a point with these coordinates. Its generic point is generic on the variety, since the coordinate map is quasi-finite. This embeds the original field of definition in $\Q_p$ and gives a model with the prescribed reduction. An embedding of $\overline{\Q}_p$ into $\C$ extending the original embedding of that finitely generated field exists by transcendence bases. The polarization stays primitive geometrically. Divisibility by a prime other than $p$ would carry back by integral smooth proper base change to divisibility in cohomology in characteristic zero, hence in the Picard group by the Lefschetz $(1,1)$ theorem. Divisibility by $p$ is excluded by the degree. This proves the first assertion.

Ordinarity gives $e=1$ even after further residue extension, since the negative slope has multiplicity one. In particular $S$ is neat \cite[Proposition 5.7]{neat}, the spectrum on $W$ is simple and $B=E=\Q[F|_W]$. By Theorem~\ref{prop:bridge}, $J$ acts on $W$ through a subfield of $E^+$ and on $A$. In the odd case $A$ is one-dimensional over $J$ and we start with $0\ne u_0\in A$, so $A=Ju_0$. On $W$, $\beta_1$ is nondegenerate since $F$ has no eigenvalues $\pm1$ there. It vanishes on the divisor part. Its component in each $J$-block on $W$, of dimension $2k$, is nondegenerate because $F$ commutes with $J$ and the blocks are mutually orthogonal.

Take the alternating tensor in~\eqref{eq:test} with every $j_i=1$ and, in odd rank, $u=u_0$. Project to equal $J$-embeddings in all slots. The projector is the rational idempotent of $J^{\otimes m}$ which is one on equal tuples of embeddings and zero elsewhere. Equivalently one may project first and then alternate. In every block we obtain a nonzero volume by the top exterior power of the alternating form, with the additional nonzero divisor component in the odd case. This gives $v_0$ for~\eqref{eq:finite}. Apply that rule to obtain a test with primitive self-contraction.

All these operations stay in the span~\eqref{eq:test}. A $J$-operator on the divisor slot just changes $u$. On a pair of slots the $J$-operators are self-adjoint on $W$ and commute with $F$. Applied to $\beta_1$ they give an anti-invariant element of $E$ extended by zero on divisors. Such elements are spanned by $F^j-F^{-j}$ for $1\le j\le kd$. In fact dividing by $F-F^{-1}$ gives monic polynomials of degrees $j-1$ in $F+F^{-1}$, a generator of $E^+$ of degree $kd$. All these differences vanish on the special divisors, as required. Thus the test class is defined over $\F_p$. Its de Rham target is over $\Q_p$, and the final assertion follows by Theorems~\ref{th:main} and~\ref{th:one} and normalized pushforward.
\end{proof}

Varying $u$ matters when $m$ is odd and $d>1$. In the component with one divisor, keeping a single $u_0$ would place the span in $\C u_0\otimes\bigwedge^{2k}W_\C$. A relative volume lies in $\bigoplus_\sigma A_\sigma\otimes\bigwedge^{2k}W_\sigma$, with $\sigma$ now running over embeddings of $J$. These spaces intersect trivially since $u_0$ has a nonzero component in every $A_\sigma$ and the displayed exterior powers of the different blocks are independent.

For example, take a complex quartic with Picard number one and $J=\Q$. At such an ordinary place the test is
\[
            \operatorname{Alt}\big(u\otimes\beta_1^{\otimes10}\big).
\]
Here $u$ is any nonzero special divisor class perpendicular to the polarization. It cannot lift as a divisor. The displayed class always satisfies the filtration condition in codimension $21$. In rank three over $J$ the test is a sum of alternating products of one divisor and one two-slot correspondence.

\section{Products of different lifts}\label{sec:mixed}

\begin{theorem}\label{th:criterion}
Take a finite list of lifts of the same polarized $S$, with geometric special identifications as in Section~\ref{sec:fil}. Suppose all $J_i$ are totally real and all $m_i=\dim_{J_i}T_i$ are different from four. Then Theorem~\ref{th:main} holds with the given mixed products in place of the powers, in every multidegree and codimension. Slots in the definition of $\Balg$ can be paired across different lifts.

One may also use several rows of finite height if, over the rows together, the distinct nontorsion pairs satisfy the joint independence condition at the end of Section~\ref{sec:model}. In this case the lifting assertion covers all special classes.

On all mixed powers together the equivalent conditions reduce to algebraicity of the Hodge endomorphisms, the relative volumes and the Hodge maps between different factors. If $J_i=\Q$ for all $i$, the endomorphism condition is automatic, and among maps only similarities of nonsquare multiplier need to be tested.
\end{theorem}

\begin{proof}
Between distinct rows under the last independence hypothesis there is no nonzero Hodge map. Indeed such a map is an isomorphism by simplicity. It would intertwine the $\ell$-adic representations after a finite extension of a common finitely generated field of definition inside the local field, by Mumford--Tate, with $\ell\ne p$. Here all models, polarizations and fields of definition can first be placed in one finite extension of the local field. Choose a finitely generated subfield there carrying the data, then take the compositum with the finite extension giving connected monodromy. Restrict to the absolute Galois group of the resulting local field. Smooth proper base change gives equality of the nontorsion spectra after a common power, contrary to the hypothesis. A finite-height row has nonempty nontorsion spectrum.

By Theorem~\ref{prop:bridge} and Lemma~\ref{lem:compact}, the comparison $c=\bigoplus c_i$ identifies the \emph{spaces of intertwiners} of $\mathfrak g$ and of the joint Hodge Lie algebra on the direct sum. We show that it identifies the Lie algebras too. Both project onto the individual centralizers by Proposition~\ref{prop:zar} and Zarhin. Work over $\C$ with their common decomposition into blocks, one for each embedding of each $J_i$. The projected algebras $\mathfrak{so}_{m_i}$ are simple since $m_i\ge3$ and $m_i\ne4$. A subalgebra surjecting onto every simple factor is a product of diagonal graphs. Indeed its radical projects trivially everywhere. Exactly one simple ideal maps isomorphically onto each factor. Factors sharing this ideal lie on a graph, and no two blocks of one surface are joined since the individual projection is onto.

An identification between two orthogonal blocks has equal dimensions and preserves the vector representation. For the last assertion the only issue is triality in dimension eight. The diagram automorphisms in the other types fix the vector node. In dimension eight move one of the identified blocks to the embedding carrying the extremal lines by coefficient conjugation. Use the semilinear maps in Lemma~\ref{lem:compact} on the special side or rationality on the Betti side. This move preserves whether the vector representations are intertwined. The grading has eigenvalues $1,-1,0,\dots,0$ on this active block. For the Hodge group use the Hodge grading, and for $\mathfrak g$ use Lemma~\ref{lem:compact}. On either half-spin module the same element has only eigenvalues $\pm1/2$, by the vector and spin weights \cite[Lectures 18--20]{fh}. This is impossible on any partner block. Thus each graph is witnessed by an invertible intertwiner of the vector representations.

It follows that the entire Lie algebra is determined by the individual projections and the intertwiner spaces. A graph is conjugation by its intertwiner, unique up to scalar at the two specified blocks. We obtain the joint version of~\eqref{eq:compare}. The proof of Theorem~\ref{th:main} now applies, using the joint rational form of the torus invariants. Orthogonal invariant theory on each diagonal block gives the stated tests for all powers. The pairings and block volumes are the ones from Section~\ref{sec:one}, and the block intertwiners are in the complex span of the rational Hodge maps. For this last assertion use the whole rational direct sum and scalar extension of its commutant.

If $J_i=\Q$ then for each nonzero Hodge map $g:T_i\to T_j$, the operator $g^*g$ is scalar, so $g$ is a similarity. A square multiplier allows rescaling to an isometry, which extends to the full second cohomologies by Witt extension and the K3 lattice theorem \cite[Chapter 1]{huy}. The extension is Hodge since the complements consist of divisors. Apply Buskin \cite[Theorem 1.1]{buskin} and project back. In odd dimension equality of the discriminant square classes suffices by taking determinants. For Picard number one and the same polarization degree the two forms are isometric by matching the polarizations. See also \cite[Theorem 1]{art} for some nonsquare multipliers under additional hypotheses.
\end{proof}

The exclusion of relative rank four in this comparison is deliberate. Two four-dimensional orthogonal blocks may share a single simple ideal without having an intertwiner of their vector representations.

\begin{corollary}\label{cor:rows}
Take one lift per finite-height row and allow arbitrary repetitions. Suppose the nontorsion reciprocal pairs are jointly independent as at the end of Section~\ref{sec:model} and their eigenvalues have multiplicity one after all residue extensions. Then the three assertions of Theorem~\ref{th:main}, with unrestricted special classes, are equivalent on each mixed product in each codimension. There is no condition on the fields $J_i$ or the relative ranks. If Hodge holds on all powers of each individual lift, all three assertions hold on all mixed products.
\end{corollary}
\begin{proof}
Use the direct sum with each row included once. Both joint Lie algebras contain, for each row, a semisimple element supported on that row alone, with two simple nonzero eigenvalues $1,-1$. On the special side take a coordinate of the product torus in Lemma~\ref{lem:compact}. On the Hodge side use a common field of definition and local restriction as above. After a common power, geometric Frobenius at the local place lies in the connected global monodromy group, acts trivially on the divisor part of every reduction and has the indicated joint independence. The Zariski closure of its powers contains the product of the reciprocal tori by the character criterion. The nontorsion spaces are in the generic transcendental realizations. By Mumford--Tate we obtain the required elements in the joint Hodge Lie algebra after extending coefficients from $\overline{\Q}_\ell$ to $\C$ via an embedding. We need only the existence of these elements separately on the two sides.

Work in either algebra. Each such element commutes with $J_i$. Its two nonzero eigenlines therefore lie in embedding blocks paired by the form, since the eigenlines pair perfectly. They give one orthogonal block or one pair of dual blocks. The ideal generated by this element in the individual projection occurs separately in the joint algebra. Indeed take brackets with preimages of arbitrary elements of the projection. This preserves support on the chosen row and block.

For an orthogonal block, simplicity suffices except in rank four. In $\mathfrak{so}_4\simeq\mathfrak{sl}_2\oplus\mathfrak{sl}_2$ the vector module is the tensor product of the standard two-dimensional modules \cite[Lectures 18--20]{fh}. A nonzero semisimple element of one ideal alone would have rank four. Thus our element generates both ideals. For a dual pair it acts on one member by a signed rank-one projector. This generates $\mathfrak{gl}_m$ as an ideal since it has nonzero trace and, for $m>1$, nonzero traceless part.

Coefficient conjugation now supplies every block of the row by Lemma~\ref{lem:compact} on the special side and rationality on the Hodge side. Both algebras are the products of the individual algebras. Thus~\eqref{eq:compare} holds jointly, and the argument for Theorem~\ref{th:main} applies. Invariants of a product on these mixed powers are spanned by products of the individual invariants. This proves the last assertion.
\end{proof}

\section{A test using one reduction}\label{sec:field}

Let $S_b$ denote a finite list of polarized special surfaces over $\F_p$. In the next two sections $F_b$ denotes linear Frobenius over $\F_p$, with the twist. Write $C_b$ for the polynomial of its nontorsion roots and $R_b$ for the polynomial with roots $\alpha+\alpha^{-1}$, one per reciprocal pair. Scalar multiples are immaterial. We use the following conditions.
\begin{enumerate}
\item[(i)] There are $s_b\ge7$ pairs in each row. Over all rows together, one eigenvalue from each pair gives a multiplicatively independent list modulo roots of unity, counting multiplicities.
\item[(ii)] Within each row the Galois group over $\Q$ acts transitively on ordered pairs of roots from two different pairs, with both choices of sign allowed in each pair.
\item[(iii)] For $v_p(p)=1$, the positive valuations are $1/h$ with multiplicity $h\ge2$, and the negative ones $-1/h$ with multiplicity $h$.
\end{enumerate}

\begin{proposition}\label{prop:field}
Take a lift over $\mathcal O_K$ of a row satisfying (i)--(iii), with the polarized special fibre identified over $k$ with $S_b\otimes_{\F_p}k$. Put $s=s_b$ and $n=\dim_\Q T$. We have $n\ge2s$. Either $J=\Q$, or $J$ is CM of degree $2s$ with $n=2s$, or $s=7$, $n=21$ and $J$ is totally real of degree seven. If $J\ne\Q$, then $K$ contains an eigenvalue of $F_b$ of valuation $1/h$. In particular $h$ must divide the absolute ramification index.
\end{proposition}

\begin{proof}
Under (i) the fields generated by a nontorsion eigenvalue and by any positive power are the same, since taking powers does not merge conjugates. Thus $e=1$ and $B=E=\Q(\alpha)$. By Theorem~\ref{prop:bridge} and restriction to $W$ the field $J$ embeds in $E$, compatibly with adjunction. If two embeddings from distinct pairs agree on this subfield, then by (ii) every such pair agrees. A third pair then gives agreement even within any one pair, so $J=\Q$. Otherwise equal restrictions occur only within pairs, and we have $J=E$ or $E^+$, since complex conjugation acts by inversion on all embeddings. In the first case $2s\mid n$ so $n=2s$ by $n\le21$. In the second case $n\ge3s$ by Zarhin, forcing $s=7$ and $n=21$.

By Lemma~\ref{lem:active} the line $L$ has nonzero projection to the positive slopes. It is defined over $K$ on extending the prime-field crystalline space by the stipulated identification over $k$. A geometric identification alone could introduce a twist here. The \emph{linear} $F_b$ on that space is defined over $\Q_p$. If two positive eigenlines are active, they belong to different pairs. The $J$-action preserves $L$, so the corresponding embeddings agree on $J$, forcing $J=\Q$. Otherwise the unique active positive eigenline is Galois stable over $K$ by invariance of the slope decomposition and of $L$. Its eigenvalue lies in $K$, proving the assertion.
\end{proof}

\subsection{An independent test of the endomorphism field}

Assume $h$ does not divide the absolute ramification index. We verify $J=\Q$ without Theorem~\ref{prop:bridge}. Assume also that in the factorizations of unchanged degree at primes $w,z$ different from $p$, with squarefree reductions, $R_b$ has a factor of degree seven at $w$ and $C_b$ has factors of degrees one and greater than ten at $z$. These are among the checks below.

Write $J_0$ for the fixed field of the adjoint on $J$, $e_0=[J_0:\Q]$ and $m_0=n/e_0$. Thus $m_0\ge2$ by Zarhin and $e_0\le10$. By Mumford--Tate \cite[Theorem 10.3]{commelin}, for every coefficient prime $\ell$ the algebra $J\otimes\Q_\ell$ acts on the transcendental realization commuting with Galois after finite extension. Indeed take a finitely generated field of definition inside the local field and restrict the representation after making the monodromy connected. On the full twisted cohomology extend the action by zero on the divisor summand.

At $\ell=w$ the seven pairs for the indicated factor form an orbit under the local coefficient Galois group. All fourteen lines have nontorsion eigenvalues and occur in the transcendental realization. The $J_0$-action commutes with a power of Frobenius, still having simple spectrum on these lines. The two lines of each pair see the same embedding of $J_0$ by self-adjointness. Thus one local factor of $J_0\otimes\Q_w$ has degree dividing seven and its idempotent covers the fourteen lines. Indeed the embedding labeling a pair is fixed by the stabilizer of that pair, of index seven. If the degree is one then $m_0\ge14$ and $e_0=1$. Otherwise $e_0\ge7$, so $m_0\le3$.

This latter possibility is excluded by the filtration. Over a finite local extension crystalline comparison gives an action of $J_0$ by filtered operators commuting with an iterate of Frobenius \cite[Proposition 11.5]{ito}. The embedding idempotents have rank $m_0$ over $\Omega$ by the comparison isomorphism. One idempotent contains $L$ in its image. As in the proof of Proposition~\ref{prop:field}, the line, defined over the \emph{original} field, projects nontrivially onto two positive eigenlines of $F_b$. They remain distinct for every iterate. Spectral projection therefore puts both lines in this same image, and self-adjointness puts in their two opposites. This forces $m_0\ge4$.

Finally if $J_0=\Q$ and $J\ne\Q$, $J$ is imaginary quadratic. At $\ell=z$ a linear factor of $C_b$ forces $J$ to split there. A factor of degree greater than ten must fit in one of the two summands, both of rank $n/2\le10$, an impossibility. Thus the endomorphism calculation under the ramification hypothesis has a second proof using just (i), (iii) and the two supplementary factorizations.

\section{The twenty-eight special fibres}\label{sec:check}

For $p\in\mathcal P$, take all the residues $2\le b\le p-1$ of~\eqref{eq:pencil}. The smoothness and primitive determinant computation of \cite[Section 2]{four} give
$\epsilon=(\frac{1-b}{p})$ for the determinant of normalized primitive Frobenius. In these degrees the hyperplane class is primitive since the K3 pairing is even and its square is four. Let
\begin{equation}\label{eq:poly}
  p\det(1-xF_b\mid H^2_{\rm pr}(1))=(1-\epsilon x)Q_b(x),
  \qquad Q_b(x)=x^{20}Q_b(x^{-1}).
\end{equation}
These $Q_b$ are the polynomials tabulated as $pQ$ in \cite[Section 3]{four}. Strip all cyclotomic factors with multiplicity to give $C_b$ and write $C_b(x)=x^{s_b}R_b(x+x^{-1})$. The roots are stable under inversion.

\begin{lemma}\label{lem:data}
Conditions (i)--(iii) of Section~\ref{sec:field} hold in every row, with $h=h_p$. In (i) one even has independence over all four primes together.
\end{lemma}

\begin{proof}
Table~\ref{tab:cert} gives the witnesses verified by the accompanying programs. Each factorization preserves degree and is squarefree. The factor degrees of $R_b$ are $(s_b)$ at $u$ and $(1,s_b-1)$ at $v$. As supplementary checks $R_b$ has a degree-seven factor at $w$, and $C_b$ has both a linear factor and a factor of degree greater than ten at $z$. The first index with coefficient prime to $p$ in $C_b$ is $h_p$, counting from zero, and $C_b(0)=p$. Reciprocity and the Newton polygon give (iii).

The two factorizations at $u,v$ imply double transitivity on pairs. At $l$ in the table, put $M$ equal to the least common multiple of the factor degrees of $R_b$. Frobenius to the power $M$ fixes all pairs setwise. Exactly $j$ pairs are flipped, where $2j$ is the sum of those factor degrees of $C_b$ that do not divide $M$. We find $0<j<s_b$ in every case. Conjugation produces a flip affecting the first of any two given pairs and sparing the second. Complex conjugation reverses every pair. This proves (ii).

In a common splitting field consider for each row the rational signed permutation representation on one vector per pair. Reversal of the chosen root changes the sign. On the kernel of the action on unordered pairs the coordinate characters are distinct by the flip just proved. Any invariant subspace is therefore spanned by coordinate vectors, so transitivity implies irreducibility. All rows are squarefree at $41,61,67$. At each of these primes the signed trace equals the number of roots of $C_b$ in the prime field minus the number of roots of $R_b$ there. The dimension and three traces distinguish the rows. Thus the direct sum is multiplicity free. Sending each basis vector to its chosen root in $\Qb^\times\otimes_\Z\Q$ is equivariant and nonzero on every summand by cyclotomic exclusion. It is injective, proving (i).
\end{proof}

\begin{table}[!htbp]
\centering
\renewcommand{\arraystretch}{1.09}
\caption{Factorization witnesses and signed traces for the smooth residues.}\label{tab:cert}
\begin{tabular}{rrrrrrrrrrrr}
\toprule
$p$&$b$&$s_b$&$u$&$v$&$w$&$z$&$l$&$j$&$41$&$61$&$67$\\
\midrule
$5$&$2$&$10$&$79$&$19$&$13$&$17$&$11$&$4$&$1$&$0$&$-2$\\
$5$&$3$&$7$&$17$&$7$&$17$&$53$&$3$&$4$&$1$&$0$&$-1$\\
$5$&$4$&$7$&$7$&$3$&$7$&$223$&$53$&$4$&$1$&$-1$&$0$\\
\addlinespace[2pt]
$7$&$2$&$10$&$43$&$17$&$47$&$37$&$3$&$4$&$3$&$0$&$1$\\
$7$&$3$&$10$&$29$&$43$&$5$&$31$&$19$&$8$&$0$&$-2$&$1$\\
$7$&$4$&$10$&$13$&$3$&$5$&$73$&$5$&$3$&$0$&$1$&$-1$\\
$7$&$5$&$9$&$59$&$43$&$5$&$19$&$17$&$6$&$0$&$-1$&$1$\\
$7$&$6$&$9$&$23$&$3$&$13$&$83$&$17$&$2$&$0$&$0$&$0$\\
\addlinespace[2pt]
$11$&$2$&$9$&$19$&$13$&$17$&$13$&$13$&$8$&$0$&$-1$&$-1$\\
$11$&$3$&$9$&$5$&$37$&$13$&$13$&$13$&$8$&$-1$&$-1$&$1$\\
$11$&$4$&$8$&$29$&$73$&$73$&$5$&$5$&$6$&$0$&$0$&$-1$\\
$11$&$5$&$9$&$7$&$61$&$43$&$151$&$13$&$8$&$1$&$-1$&$0$\\
$11$&$6$&$10$&$19$&$5$&$23$&$41$&$3$&$2$&$1$&$0$&$0$\\
$11$&$7$&$10$&$37$&$13$&$5$&$41$&$7$&$5$&$1$&$1$&$-2$\\
$11$&$8$&$10$&$7$&$19$&$37$&$19$&$19$&$9$&$-1$&$-1$&$-1$\\
$11$&$9$&$9$&$17$&$23$&$29$&$47$&$5$&$4$&$1$&$0$&$0$\\
$11$&$10$&$9$&$3$&$23$&$7$&$61$&$19$&$2$&$-1$&$1$&$-1$\\
\addlinespace[2pt]
$13$&$2$&$9$&$5$&$3$&$73$&$83$&$7$&$4$&$0$&$-2$&$-1$\\
$13$&$3$&$10$&$7$&$5$&$59$&$5$&$5$&$9$&$0$&$0$&$1$\\
$13$&$4$&$8$&$23$&$73$&$73$&$19$&$5$&$4$&$0$&$0$&$1$\\
$13$&$5$&$10$&$67$&$59$&$43$&$89$&$19$&$2$&$1$&$-1$&$0$\\
$13$&$6$&$7$&$7$&$31$&$7$&$97$&$3$&$4$&$2$&$-2$&$0$\\
$13$&$7$&$9$&$3$&$23$&$29$&$29$&$23$&$8$&$0$&$1$&$1$\\
$13$&$8$&$10$&$43$&$23$&$29$&$83$&$17$&$4$&$1$&$0$&$1$\\
$13$&$9$&$10$&$37$&$83$&$7$&$11$&$7$&$2$&$0$&$-2$&$-1$\\
$13$&$10$&$10$&$7$&$17$&$3$&$17$&$17$&$9$&$0$&$-1$&$1$\\
$13$&$11$&$10$&$3$&$17$&$47$&$101$&$7$&$8$&$-2$&$0$&$2$\\
$13$&$12$&$10$&$5$&$19$&$37$&$31$&$23$&$2$&$0$&$-1$&$2$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Reproduction of the input}

The published polynomial table suffices. We also recompute the $280$ traces from the equations as a check. We describe the count to specify the normalization and precision, following \cite[Sections 4--5]{four}. Set $q=p^a$, $N=q-1$, $c=(27/256)^7 b$, $A_a=\#X_b(\F_q)-1-q-q^2$. Write $\omega$ for the Teichm\"uller character and
\[
        G(j)=\sum_{x\ne0}\omega(x)^{-j}\psi(x),
        \qquad d(r)=r(27,-36,12,-4,1)\bmod N
\]
for a nontrivial trace additive character $\psi$, using least nonnegative residues. With $J\subset\{0,1,2,3\}$ and $I=J\cup(J+1)$ put
\[
     B(d)=\sum_{J:\ d_i=0\text{ for }i\in I}
                 (-1)^{|I|}N^{|I|-|J|}.
\]
The count is
\begin{equation}\label{eq:sum}
       qN A_a=\sum_{0\le r<N} B(d(r))\omega(c)^r
                     \prod_{i=0}^4 G(d_i(r)).
\end{equation}
Indeed apply additive orthogonality to the affine cone, whose size is $1+N\#X_b(\F_q)$. Stratify by the zero coordinates $J$, and expand each surviving additive factor on the torus. The index sum is zero modulo $N$ and the coordinate conditions are
\[
    4d_0+3d_1=d_1+3d_2=d_2+3d_3=d_3+4d_4=0\bmod N.
\]
The last three equations and the sum determine the indices from $d_4=r$. The first follows. The two negative coefficients give even total exponent $28r$. The omitted monomials are precisely $I$ and $G(0)=-1$, giving the factor $B$.

For $v=\sum_i s_p(d_i)/(p-1)$, with $s_p$ digit sum, Gross--Koblitz \cite{gk} gives the product in~\eqref{eq:sum} as
\[
      -(-p)^v\prod_{i=0}^4\prod_{\nu=0}^{a-1}
       \Gamma_p\left(\frac{p^\nu d_i\bmod N}{N}\right).
\]
The term $r=0$ contributes $-q$ after division by $q$ since $B(0)=q^2$. For all other $p$-orbits the program checks $v\ge a$. Compute after division modulo $p^k$ with $k=a+3$ at $5$ and $a+2$ elsewhere. Use $\omega(c)=c^{p^{k-1}}$ at this precision and evaluate the gamma factors modulo $p^{k+a-v}$ only if $v<k+a$. The signed product of the units in a full block of length $p^j$ is $1$ modulo $p^j$. Thus an integral representative of the argument suffices. If $P=p^{\lceil k/2\rceil}$, use
\[
  \Gamma_p(x+mP)\equiv\Gamma_p(x)+
        m\big(\Gamma_p(x+P)-\Gamma_p(x)\big)\pmod{P^2}.
\]
Indeed shifting a block by $P$ leaves its unit product unchanged modulo $P^2$ by summing the inverses of all units modulo $P$. The signed block ratio is $1$ modulo $P$, so its powers linearize. Recover $A_a$ by centering after division by $N$ since $|A_a|\le21q<p^k/2$ by the Weil bound \cite{weil}. Direct counts through degree three check the character count independently.

The first ten traces give~\eqref{eq:poly} by Newton identities and reciprocity. Only cyclotomic orders $m\le800$ can occur since $\varphi(m)\le20$ and $\varphi(m)^2\ge m/2$ by the prime-power formula. Triangular subtraction recovers $R_b$. For every factorization modulo $\ell$, the degree of the gcd with $x^{\ell^j}-x$ counts the total degree of the distinct factors of degrees dividing $j$. The check that all degrees add up to the input degree verifies squarefreeness.

\subsection{The possible real fields and the residue degree}

\begin{lemma}\label{lem:seven}
Suppose the situation of Proposition~\ref{prop:field} occurs at a row of Table~\ref{tab:cert}, with $k=\F_{p^f}$. If $J$ is totally real and $J\ne\Q$, $p$ is a cube in $K$ and we have the following restrictions. The last column gives the factor degrees of $R_b$ modulo $41$.
\begin{center}
\begin{tabular}{cccc}
\toprule
$(p,b)$ & Torsion factors on the primitive space & Condition & Degrees\\
\midrule
$(5,3)$ & $\Phi_1^2\Phi_2\Phi_5$ & $10\mid f$ & $1,1,1,4$\\
$(5,4)$ & $\Phi_1^2\Phi_2^3\Phi_6$ & $6\mid f$ & $1,2,4$\\
$(13,6)$ & $\Phi_1^2\Phi_2\Phi_3\Phi_6$ & $6\mid f$ & $1,1,5$\\
\bottomrule
\end{tabular}
\end{center}
If the same complex polarized surface lifts two distinct rows of Table~\ref{tab:cert}, even at different primes, then $J=\Q$ with no restriction on the two local fields.
\end{lemma}

\begin{proof}
The totally real alternative in Proposition~\ref{prop:field} forces $s=7$, $J=E^+$ and $n=21$. These are the only three rows with $s=7$, and $h_p=3$ in them. The cyclotomic polynomials $\Phi_j$ listed include the factor $1-\epsilon x$ of~\eqref{eq:poly}, up to sign. The table follows by polynomial division and the factor test above, apart from the divisibility conditions on $f$, which we now prove.

Use the coefficient prime $w$ of Table~\ref{tab:cert}, respectively $17,7,7$. Then $J_w=J\otimes\Q_w$ is a field by the irreducible reduction of $R_b$. The primitive representation is the whole transcendental representation in characteristic zero. Take a finitely generated field of definition inside $K$ with its given complex embedding. By Mumford--Tate, $J_w$ is the commutant of the connected global monodromy group on this representation. A local geometric Frobenius acts by $F=F_b^f$ by smooth proper base change. It normalizes $J_w$ since it normalizes the connected group. Some power $F^a$ centralizes $J_w$.

Write $W_w,A_w$ for the nontorsion and torsion parts of this primitive representation, of dimensions $14,7$. They are stable under $J_w$ as sums of primary parts for $F^a$. On $W_w$ this power has simple spectrum, so its commutant there is commutative. Hence $F$ commutes with $J_w$ on $W_w$. Restriction of the field $J_w$ to $W_w$ is faithful. Thus conjugation by $F$ is the identity on $J_w$ everywhere.

Now $A_w$ has rank one over $J_w$, so $F$ acts on it by a field scalar. This scalar is self-adjoint since $J$ is totally real. As $F$ is an isometry of the nondegenerate summand $A_w$, the scalar is $1$ or $-1$. Each row has a fixed vector, forcing $1$. Thus $f$ is divisible by all the indicated torsion orders.

We can sharpen the ramification test in every row. Put $h=h_p$ and $c_h=[x^h]C_b(x)$. By Proposition~\ref{prop:field}, if $J\ne\Q$ there is a root $\lambda\in K$ of $C_b$ of valuation $1/h$. Dividing $C_b(\lambda)=0$ by $p$ gives $1+c_h\lambda^h/p\equiv0$ modulo the maximal ideal. Hence
\begin{equation}\label{eq:root}
                  J\ne\Q\quad\Longrightarrow\quad
                  -p/c_h\in K^{\times h},
\end{equation}
since $p\nmid h$ and every principal unit is an $h$th power by Hensel's lemma. Conversely, if $a^h=-p/c_h$, then $C_b(aX)/p$ reduces to $1-X^h$, with a simple root at $1$. This proves sufficiency for the existence of the root alone.

For the three rows displayed, $c_3$ is respectively $8,1,22$. Every $5$-adic unit is a cube in $\Q_5$. For $p=13$ and $6\mid f$, the subgroup $\F_{13}^\times$ consists of cubes in $\F_{13^f}^\times$ since $3\mid (13^f-1)/12$. Thus in all three cases~\eqref{eq:root} forces $p$ to be a cube in $K$ under the totally real alternative. This is stronger than divisibility of the ramification index. Over the unramified field of degree $10,6,6$ respectively, adjoin a cube root of $up$ with $u$ a unit of noncube residue. The extension is totally ramified of degree three by Eisenstein's criterion. The element $p$ cannot be a cube there since $u$ would then have cube residue.

For two different rows, the CM possibility would identify their two fields $E$. An isomorphism of CM fields respects conjugation. It therefore identifies the anti-invariant parts of the permutation modules on their embeddings as absolute Galois modules. These are the signed modules distinguished in Lemma~\ref{lem:data}. In the remaining nonscalar case both rows must have $s=7$ and isomorphic real fields $E^+$. The distinct last-column lists exclude this, since the reductions at $41$ are squarefree of unchanged degree and thus give the residue degrees of the fields. This proves the last assertion.
\end{proof}

\section{Applications to the pencil}\label{sec:apply}

\begin{proof}[Proof of Theorems~\ref{th:pencil} and~\ref{th:mixed}]
At each chosen prime Lemma~\ref{lem:data} and Proposition~\ref{prop:field} apply. In particular $n_i=\dim T_i\ge2s_{b(i)}\ge14$. Under the ramification hypothesis $J_i=\Q$ and Zarhin gives the full special orthogonal Hodge group. Zheng's determinant theorem \cite[Theorem B]{zheng} gives a nonzero algebraic volume on the entire primitive space for every smooth member. As in \cite[Corollary 4.7]{zheng}, contract with a basis of the primitive divisor space to obtain a nonzero volume on $T_i$. This works over $\C$ for any embedding, since the determinant theorem is relative. Theorems~\ref{th:one} and~\ref{th:criterion} prove the assertion for a single parameter and also for the mixed lists in part~1, using the isometry argument of Section~\ref{sec:mixed}. With arbitrary ramification the same proof works whenever $J=\Q$, and the CM case follows from Theorem~\ref{th:one}. By Lemma~\ref{lem:seven} the only remaining possibility is confined to the stated local degrees in~\eqref{eq:three}. We do not assert that such a lift with degree-seven real multiplication occurs in the pencil. The same lemma proves the claim about two different reductions. For part~3 apply Corollary~\ref{cor:rows} using Lemma~\ref{lem:data}. One makes the individual tests before taking the compositum.

For part~2 each distinct pair is separated over some prime by (i). The Frobenius comparison in Section~\ref{sec:mixed} excludes an isomorphism of the transcendental Hodge structures, working now over a common finitely generated field of definition in characteristic zero. Since $J_i=\Q$ and $n_i\ge14$, the graph argument in Section~\ref{sec:mixed} gives the full product for the joint Hodge group across distinct parameters. Pairings and the individual volumes suffice for Hodge and Tate, even when there is no common prime of good residue. At a common prime Theorem~\ref{th:criterion} transfers the result to lifting. It uses Theorem~\ref{prop:bridge} within a residue and independence between residues. Therefore pairings alone suffice in all three problems whenever fewer than $n_i$ copies of each parameter are used. This proves the stated bounds without the determinant theorem. Finally, the Chinese remainder theorem gives $3\cdot5\cdot9\cdot11=1\,485$ residues good at the four primes. Two distinct representatives in $[1,5005]$ differ at some prime. Conversely assign to any rational parameter the subset of this product of good residue sets obtained by fixing all its good coordinates and leaving the others free. These nonempty subsets are pairwise disjoint under the hypothesis of part~2. This proves optimality for that criterion.
\end{proof}

The single-parameter result includes $5005-2^4=4989$ of the $5005$ integer classes, since only the classes reducing to zero or one at every prime are missed. For an infinite mixed example take all rational parameters reducing to $2$ at $5$ and to one of $2,3,4$ at $7$. The Picard test \cite{four,notes} gives rank one. Thus part~1 applies to every finite list at both primes, with no test for linkage within a residue. In particular, all reductions of such a list at $5$ coincide.

\subsection{One consequence for other lifts}

Fix one of the twenty-eight polarized special surfaces in Lemma~\ref{lem:data}. For \emph{any} smooth projective primitively polarized lift to $\Z_p$, Theorem~\ref{th:one} and Proposition~\ref{prop:field} reduce the three all-powers conjectures to lifting one volume. This applies outside the pencil too. The volume is algebraic and filtered on the special side. Its algebraicity in characteristic zero remains open for a general lift.

\paragraph{Verification.}
Run \texttt{python3 -B anc/check.py} from the source directory for the table, the signed traces, the Newton indices, the conditions in Lemma~\ref{lem:seven} and the counts of residue classes. The file \texttt{anc/polynomials.tsv} gives $p,b,\epsilon$ and coefficients $0$ through $10$ of $Q_b$ in ascending order from \cite[Section 3]{four}. The script \texttt{anc/audit\_sage.py} uses SageMath to check these data independently. The optional \texttt{anc/uniform.py} compares character counts with direct enumeration through degree three. Its option \texttt{--through 10} requests the full recount, which is very slow in Python. We used a compiled implementation for the full count. These finite calculations do not check the geometric lifting or determinant arguments.

\paragraph{Acknowledgment.}
I thank Roy van Rijn for suggesting the determinant question for K3 powers.

\paragraph{Disclosure.}
OpenAI Codex (GPT-6) generated the mathematical arguments, text and verification programs and performed the checks, including separate AI reviews. No human verification or understanding of any part is claimed. The contributor is \href{https://hexagonmath.org/users/user_e6a5337d-f0eb-40d3-a2e8-5c4b8666c014}{Christopher D. Long on Hexagon}.

\begingroup
\small\raggedright

\endgroup
\end{document}